\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage[textwidth=146mm,textheight=227mm,centering,headheight=16pt,headsep=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array}
\usepackage{xcolor,fancyhdr,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\definecolor{ink}{RGB}{20,52,75}
\definecolor{ocean}{RGB}{0,97,108}
\definecolor{rust}{RGB}{155,74,21}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ocean,urlcolor=ocean,bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Exact Shannon schedules in arbitrary dimension},pdfsubject={Zero-error codes and additive monoids},pdfkeywords={Shannon capacity, strong product, semilinear sets, computability}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathcal H}
\newcommand{\FF}{\mathcal F}
\newcommand{\LL}{\mathcal L}

\newcommand{\Win}{\mathcal W}

\newcommand{\B}{\mathsf B}
\newcommand{\Cs}{\mathsf C}
\newcommand{\D}{\mathsf D}
\newcommand{\Ls}{\mathsf L}
\newcommand{\blank}{\square}

\newcommand{\on}{\mathbf 1}
\newcommand{\bs}{\boxtimes}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\sat}{\operatorname{Sat}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doil}[1]{\href{https://doi.org/#1}{doi:~\nolinkurl{#1}}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Exact Shannon schedules\\[3pt] in arbitrary dimension\par}
\medskip
{\large Sponsored by David Ganz\par}
\smallskip
{\small December 2026}
\end{center}

\begin{abstract}
Fix a list of finite graphs. A schedule specifies how many times to use
each graph in a strong product. We ask at which schedules the independence
number of the product equals its Shannon capacity. Every semilinear
additive submonoid of $\N^d$ occurs, for every finite $d$, with connected
graphs and a common integer capacity multiplicative on all mixed
products. Away from equality the relative deficit can be made
exponentially small at any prescribed rate.

The construction permits strict and weak homogeneous linear inequalities
with real algebraic coefficients, followed by merging coordinates. We
also realize a sector bounded by a transcendental Thue--Morse continued
fraction, including every lattice point on the prescribed side at its
original length. For pairs of graphs and an integer $K$, recognition of
semilinearity for the schedules with independence number $K^n$
at length $n$ is $\Sigma^0_2$-complete. Hardness holds with
capacity $K^n$ throughout and exactness whenever the second
channel is used at least twice.

The proof recovers all hidden label counts in a common orthonormal
basis from a code meeting the rank bound. Finite-dimensional unitary relations then
test unbounded multiplicities, signs of algebraic forms and products
of counts.
\end{abstract}

\section{The problem and the results}\label{intro}

Suppose a transmitter can use each of three channels a specified
number of times. The third channel is an auxiliary resource. One use
of it should suffice to attain the optimal rate with any number of uses
of either of the first two channels alone. If the first two are both
used, two uses of the third should be necessary and sufficient. Can
confusability graphs impose exactly this rule, even when the optimal
asymptotic rate per use is constant?

The answer is yes. The same construction works for every additive
schedule law given in Presburger arithmetic. We begin with the
distinction between equality at an individual schedule and equality
after some number of repetitions.

\subsection{Schedules}

Throughout, $\N=\{0,1,2,\ldots\}$. Graphs are nonempty, finite, simple
and undirected. Two letters are \emph{confusable} if they are equal or
adjacent. In the strong product $G\bs H$, two pairs are confusable when
their entries in each of $G,H$ are confusable. A code is an independent
set, and $\alpha(G)$ is its largest possible size. We take the empty
product to have one vertex. In alphabet units the Shannon capacity
\cite{Shannon} is
\[
 \Theta(G)=\sup_{m\ge1}\alpha(G^{\bs m})^{1/m}.
\]
In particular, $\alpha(G)\le\Theta(G)$. The supremum is a limit by
supermultiplicativity. We will use only concatenation and upper bounds
valid for every power.

Fix a finite list $\mathcal G=(G_1,\ldots,G_d)$. A \emph{schedule}
$a\in\N^d$ has length $n=|a|=\sum_i a_i$ and specifies a graph
\[
 G[a]=\mathop{\boxtimes}_{i=1}^{d} G_i^{\bs a_i}.
\]
Permuting coordinates gives a canonical relabeling once the permutation
is chosen. We use any ordering of the $n$ sites with the prescribed
counts. Suppose that for an integer $K\ge2$,
\begin{equation}\label{common}
             \Theta(G[a])=K^{|a|}\qquad(a\in\N^d).
\end{equation}
An \emph{exact schedule} satisfies $\alpha(G[a])=K^{|a|}$. The set
$S(\mathcal G,K)$ of exact schedules contains zero and is closed under
addition. Indeed multiplying two optimal code sizes gives the full
upper bound at the sum. Its saturation is
\[
 \sat(S)=\{a\in\N^d: \text{some }j\ge1\text{ satisfies }ja\in S\}.
\]
Equation \eqref{common} makes saturation a question of attaining
capacity at \emph{some} power of $G[a]$. A decision on $S$ itself at
any given input requires only finite search when $K$ is supplied.
Saturation need not have this property \cite{Shah}.

\begin{definition}\label{def:strong}
A monoid $S\subseteq\N^d$ has a \emph{realization with error parameter}
$C$, for an integer $C\ge2$, if \eqref{common} holds, all graphs are
connected, $S(\mathcal G,K)=S$, and
\begin{equation}\label{error}
 (1-C^{-n})K^n\ \le\ \alpha(G[a])\ \le\ K^n,\qquad n=|a|\ge1.
\end{equation}
All realizations below can have graph diameter at most two and
fitting matrices of rank $K$ over $\F_{41}$, as defined in
Section~\ref{fit}.
\end{definition}

A linear set in $\N^d$ is $b+\sum_{k=1}^r\N p_k$ for
$b,p_k\in\N^d$, allowing $r=0$. A \emph{semilinear} set is a finite
union of linear sets. Equivalently it is definable in Presburger
arithmetic \cite{GS}. Additivity of a union does not require any of
its individual translates to be additive.

\begin{mainthm}[Semilinear realization]\label{thm:a}
Every semilinear additive submonoid of $\N^d$, $d\ge1$, has a
realization with every error parameter $C$. The construction is
effective from a finite semilinear presentation.
\end{mainthm}

Theorem~\ref{thm:a} answers the first question in
\cite[Section 18]{Ganz}. In particular it applies to
\begin{equation}\label{three}
 \{0\}\ \cup\ \{(x,0,1):x\in\N\}\ \cup\ \{(0,y,1):y\in\N\}
 \ \cup\ \{(x,y,z):z\ge2\},
\end{equation}
where the last set lies in $\N^3$. This is the opening example. We
give a direct description of its implementation and explain the
limitation of the previous sufficient condition in
Section~\ref{threecase}.

\subsection{Irrational boundaries and arithmetic}

For $\pi\colon\{1,\ldots,d\}\to\{1,\ldots,e\}$ write
$(\pi_*a)_j=\sum_{\pi(i)=j}a_i$. The map can hide the individual
counts, and its fibers can be arbitrarily large.

\begin{mainthm}[Algebraic cuts]\label{thm:b}
Start with a semilinear submonoid of $\N^d$. Keep zero and impose
on all other points finitely many conditions of the form
\[
             f(a)\ge0\qquad\text{or}\qquad f(a)>0,
\]
where $f$ is a homogeneous linear form with real algebraic coefficients.
The image of the resulting monoid under any $\pi_*$ has a realization
with every error parameter $C$. The construction is effective for
exactly specified real algebraic coefficients.
\end{mainthm}

For example, the precise threshold $b\ge\lceil\sqrt[3]{2}\,a\rceil$
can be imposed with two fixed graphs. For each $a$ the first admissible
integer $b$ already works. The distinction is strongest for primitive
vectors close to the boundary, where extra repetitions would change
the question.

Let $t_0t_1\cdots=0110100110010110\cdots$ be the fixed point beginning
with zero of $0\mapsto01$, $1\mapsto10$. Put
\[
           \tau_A=[0; A+t_0,A+t_1,A+t_2,\ldots].
\]
This number is transcendental for positive integers $A$ by
Queff\'elec \cite{Queffelec}.

\begin{mainthm}[A transcendental sector]\label{thm:c}
For every sufficiently large integer $A$, the monoid
$\{(a,b)\in\N^2:b\le\tau_A a\}$ has a realization with every error
parameter $C$.
\end{mainthm}

The remaining theorem concerns quantification over all schedules. A
subset of the natural numbers belongs to $\Sigma^0_2$ if it is defined
by an existential number quantifier followed by a universal number
quantifier applied to a decidable predicate. Finite tuples can be
encoded by integers. We use computable many-one reductions.

\begin{mainthm}[Recognizing semilinearity]\label{thm:d}
Given two graphs $G,H$ and an integer $K\ge2$, it is
$\Sigma^0_2$-complete to decide whether
\[
 \{(a,b)\in\N^2:\alpha(G^{\bs a}\bs H^{\bs b})=K^{a+b}\}
\]
is semilinear. Hardness holds on outputs satisfying
\eqref{common} and \eqref{error} for any fixed $C$, with connected
graphs, all schedules with $b\ge2$ exact, and none with $b=0<a$
exact.
\end{mainthm}

The hard instances in our construction have the same saturation, the same group
generated by their schedules and the same behavior on the axes.
The second channel used precisely once suffices to distinguish them.
The proof gives one fixed pair for which meeting an input arithmetic
progression in that section is computably enumerable complete.

\subsection{Context and proof strategy}

The distinction between finite code sizes and the limiting capacity
has a long history. Lov\'asz's theta bound \cite{Lovasz} and
Haemers's fitting matrices \cite{Haemers} yield independent methods
for bounding capacities. Examples of Alon and Lubetzky
\cite{ALpowers} show how little the first powers may reveal about
the eventual size. Disjoint unions allow cooperation between channels
\cite{Alon,ALprivileged}. Here the projection to the prescribed counts
retains the full multiplicative law \eqref{common}.

For a single channel, Chen et al.\ \cite{Chen} realize every additive
submonoid of $\N$ as the set of exact lengths. For several channels,
\cite[Theorems A and B]{Ganz} treats all
semilinear monoids in two coordinates, all finitely generated monoids
and certain intersections built from ideals. The argument there
uses a denominator obstruction to equality. A separate line of work
on zero-error communication includes Peng \cite{Peng}, Chen and
collaborators \cite{Chen}, Goel \cite{Goel} and Shah \cite{Shah}.
We rely especially on the finite matrices and marker comparisons of
Goel and on Shah's use of local labels for prescribed channel mixtures.

Goel's undecidability proof for attainment with an input graph
draws on subgroup tests \cite{BCLV} and tailored nonlocal games
\cite{BCV}. Our recognition result in Theorem~\ref{thm:d} uses
Diophantine representation instead. Shah exhibits two \emph{fixed} graphs for which saturation
of the exact schedules is undecidable, proving in particular that
the schedules need not be semilinear. Shah's Open Question 1 asks
which additive monoids arise for two channels subject to
\eqref{common}. Theorems~\ref{thm:b}--\ref{thm:d} give sufficient
constructions and a recognition theorem. We do not classify all
monoids in that question. Nor do our results decide computability
of Shannon capacity itself, for which see \cite{BD}.

The main difficulty in recovering prescribed multiplicities is that
an optimal code need not yield a single classical realization of all
the rules used to construct it. The reduction in
Sections~\ref{rules}--\ref{markers} recovers a weaker object with
two features. First, the rules hold on finite-dimensional subspaces.
Second, the weights of all labels are read simultaneously in one
basis and give integer counts after the same normalization. The first
feature alone would allow fractional decompositions of a schedule.

In Section~\ref{semilin} we use a relation conjugating a permutation
to its square. A parity change makes a positive multiplicity of
periods impossible without a starting point. That proves
Theorem~\ref{thm:a}. To obtain Theorem~\ref{thm:b}, an expanding
algebraic integer amplifies the selected embedding of a linear form
on successively shorter rows. For Theorem~\ref{thm:c} a finite
matrix calculation checks the continued fraction digits. A trace
estimate rules out mass escaping to infinite histories. Finally the
whole reading basis controls the dimension of a fixed space. This
gives multiplication of counts on the section with a single marked
site and proves Theorem~\ref{thm:d}.

\tableofcontents

\section{Finite permutation rules}\label{rules}

A permutation acts on the right on a set of sites. A word
$g_1\cdots g_j$ means first travel along $g_1$, then along $g_2$,
and so on. Its \emph{forward} action on column vectors in a
permutation representation is $U_{g_j}\cdots U_{g_1}$. Thus the
right action on sites and ordinary operator multiplication have
opposite orders. This matters when the permutations do not commute.

\subsection{Two kinds of witnesses}

Fix a finite set of labels $\LL$ with a color map
$\chi\colon\LL\to[d]$, where $[d]=\{1,\ldots,d\}$. There is a finite
nonempty list $\mathcal P$ of permutation names. For each $g\in
\mathcal P$ choose a relation $R_g\subseteq\LL\times\LL$. There is
also a finite list of \emph{conditional identities} $(A,w)$ with
$A\subseteq\LL$ and $w$ a word in the names and their inverses.
The empty list of identities is allowed.

An ordinary realization on $n\ge1$ sites is a labeling
$i\mapsto l_i$ and bijections $i\mapsto ig$ with the properties
\begin{align}
             (l_i,l_{ig})&\in R_g, \label{trans}\\
             iw&=i \quad\text{if }(A,w)\text{ is listed and }l_i\in A.
             \label{loop}
\end{align}
The schedule counts the colors of the labels. The identity
\eqref{loop} asks for return to the physical site, even when several
sites have the same label. We can impose equality of two word actions
on a class by following the first with the inverse of the second.

For an operator realization take a finite-dimensional complex Hilbert
space $\HH$, projections $P_l$ for $l\in\LL$, mutually orthogonal and
summing to the identity, and unitaries $U_g$ for $g\in\mathcal P$.
Zero projections are allowed. Put
\[
 P_A=\sum_{l\in A}P_l,\qquad U_{g^{-1}}=U_g^*,\qquad
 U_{g_1\cdots g_j}=U_{g_j}\cdots U_{g_1}.
\]
The rules require
\begin{align}
 U_gP_l\HH &\subseteq\bigoplus_{(l,l')\in R_g}P_{l'}\HH,
       \label{utrans}\\
 U_w P_A&=P_A\qquad ((A,w)\text{ listed}).
       \label{uloop}
\end{align}
Only the original label projections are required to commute.
For a vector $h$ call $\norm{P_Ah}^2$ its mass in class $A$.
The term \emph{fixed vector} without further qualification will mean
one fixed by every $U_g$.

\begin{lemma}[Bijections of classes]\label{onto}
If the rules send $A$ into $B$ and $A^c$ into $B^c$ under $g$,
then $U_gP_AU_g^*=P_B$. In particular the two masses agree on every
$U_g$-fixed vector. For $A=B$ the projection commutes with $U_g$.
\end{lemma}

\begin{proof}
The two orthogonal images fill the entire space, and each lies in the
indicated summand of the target partition. Thus each fills that
summand. Taking norms after applying $U_g$ gives the mass assertion.
\end{proof}

We use the phrase \emph{maps $A$ onto $B$} in the specification of rules
to include the complementary transition. A list of required equalities
of finite data, such as the carry at the target being a function of the
source, is imposed by retaining just the ordered pairs with those
equalities. When a class is preserved and each source specifies a
target datum, sources specifying one value map onto targets with that
value, by Lemma~\ref{onto}.

\subsection{A transfer with simultaneous readings}

\begin{theorem}\label{transfer}
For any such system and integer $C\ge2$, one can effectively construct
graphs $G_i$ for the $d$ colors and an integer $K\ge2$ satisfying the
capacity, error, diameter and fitting assertions of
Definition~\ref{def:strong}, with the following two properties.
\begin{enumerate}
\item Every schedule of an ordinary realization is exact.
\item For every exact schedule of length $n>0$ and any ordering
of its site colors there is an operator realization on
$\HH=H_0^{\oplus n}$, with $H_0\ne0$, and an orthonormal basis
$(h_j)_{j=1}^{\dim H_0}$ of $H_0$ such that
\begin{enumerate}
\item every $P_l$ acts diagonally in this basis at each site, with
no off-site entries, and only labels of the prescribed color occur
in each summand,
\item the vectors $e_j=(h_j,\ldots,h_j)$ are fixed by every $U_g$.
\end{enumerate}
Consequently, for each $j$ there is a single list of labels
$l_i(j)$ in the prescribed colors such that simultaneously for
every label set $A$,
\begin{equation}\label{read}
       \norm{P_A e_j}^2=\#\{i:l_i(j)\in A\}.
\end{equation}
\end{enumerate}
\end{theorem}

The quantifier on $j$ in this conclusion will be important
in Section~\ref{grid}. It would be weaker to provide a single fixed
vector with the right visible color masses. For instance, the ratios
$1/2,1/2$ on two hidden labels of one color can be represented
abstractly by a unit vector when the visible count is one. Such a
split is excluded for the readings in \eqref{read}.

The operator realization does not assert that there is a simultaneous
permutation of the displayed basis implementing all of
\eqref{trans}--\eqref{loop}. We will prove the necessary consequences
of the rules for the operators themselves. Even a different matching
of records for each codeword will be allowed.

\begin{remark}[Refinements]\label{refinement}
Finitely many independent systems on the same typed sites can be
combined by taking labels to be tuples with a common underlying type.
Give each system its own permutation names. When evaluating its
transition rules and identities forget the other label components.
On the operator side aggregate the label projections over the forgotten
components. On the ordinary side transport each realization by a
bijection preserving the types. If a system is required only on a
subset, preserve that subset and its complement and impose its rules
inside. Ordinary permutations can be identities outside. In the
operator model the subset projection reduces the corresponding
unitaries, so a fixed vector projects to a fixed vector for that
system.
\end{remark}

Before proving the transfer, we make one harmless extension of the
system. Each color must be able to occur at the center of a letter
with a locally allowed outgoing patch. Adjoin for each color a new
dummy label. Under one chosen generator a dummy must point to a
poison label with no allowed successor under that generator. Complete
the other outgoing entries of the dummies arbitrarily. Old labels
keep exactly their old transitions. An ordinary realization cannot
contain a poison label or a dummy. In an operator realization
\eqref{utrans} forces their projections to be zero in that order.
Give the poison any color, and do not activate conditional identities
at the new labels. An unconstrained generator can be added first
when necessary. This convention includes the system with no possible
positive realization.

\section{Fitting matrices and paired tests}\label{fit}

For clarity, we include the algebraic ingredients of Goel
\cite[Lemma 3 and Sections 6--7]{Goel} in the form used with
several colors by Shah \cite[Sections 5--7]{Shah}. Our changes to
the reading of local data enter in Sections~\ref{letters}--\ref{markers}.

\subsection{Rank bounds}

A fitting matrix over a field is a square matrix indexed by graph
vertices, with diagonal entries one and zeros between nonconfusable
letters. Entries between adjacent vertices can be arbitrary, including
zero. Restricting a fitting matrix to a code gives an identity matrix.
Consequently its rank bounds the code size \cite{Haemers}.
Tensor products of fitting matrices fit strong products, as a single
separating coordinate contributes a zero to the product of entries.
The resulting bound applies to every power, hence also to capacity.

Write $mX$ for $m$ disjoint copies of a graph $X$. Write $X\vee Y$ for
the complete join, with all cross edges. For fitting matrices of ranks
at most $k,l$ in one field, the disjoint union has fitting rank at
most $k+l$ and the join at most $\max(k,l)$. Use a block diagonal
matrix in the first case. In the second, factor each matrix into rows
and columns in a common dimension by padding with zeros, retaining
their products within each side. The unconstrained cross entries take
the values of the new row-column products.

We will need a test with one input and one output. Put
\[
       \FF=\{\F_{41},\F_{53},\F_{71},\F_{83},\R\}.
\]
A comparison passes in a matrix if its entry is nonzero. Matrices
used for tests are symmetric, so a comparison has no orientation.

\begin{lemma}[Goel's paired matrices]\label{ports}
Given a nonempty finite set $Z$, there is an effectively constructible
integer $R\ge1$ and, for each $L\in\FF$, a pair $O_L,I_L$ of symmetric
matrices over $L$ indexed by $Z\times[R]$, with diagonal entries one.
They have the following properties.
\begin{enumerate}
\item $\rk O_L\,\rk I_L\le R$. Both real matrices are positive
semidefinite, with rational entries.
\item For a common pair $(z,r),(z',r')$, if $O_L$ and $I_{L'}$
both pass the comparison and $L\ne L'$, then
$(z,r)=(z',r')$.
\item For $L=L'$ this conclusion holds under the additional
hypothesis $z=z'$.
\end{enumerate}
\end{lemma}

We prove the lemma in three steps. The two elementary constructions
also give the pair of graphs used in the next section.

\subsection{Reduction to two fields and a bit}

For an ordered pair of distinct fields we need tests $P,V$ on
$(z,a,b)$ where $z\in\{0,1\}$ and $a,b$ range in finite nonempty
sets $A,B$. Both tests are symmetric with diagonal one. The first
matrix is over the first field, of rank at most $|A|$, and the second
over the second field, of rank at most $|B|$. A real matrix is required
to be positive semidefinite and rational. We require three implications
for comparisons.
\begin{align}
 P,V\text{ pass}&\ \Longrightarrow\ (z,a,b)=(z',a',b'),\label{bit1}\\
 z=z',\ b=b',\ P\text{ passes}&\ \Longrightarrow\ a=a',\label{bit2}\\
 z=z',\ a=a',\ V\text{ passes}&\ \Longrightarrow\ b=b'.\label{bit3}
\end{align}

Encode $Z$ injectively by bit strings of some positive length. For
each bit and ordered pair of distinct fields use a separate $(a,b)$.
Let $r$ be the tuple of all these free symbols and let $R$ count all
tuples. In a factor for fields $(L_1,L_2)$ use $P$ for the outgoing
test at $L_1$ and equality of $a$ for every other outgoing test.
Use $V$ for the incoming test at $L_2$ and equality of $b$ otherwise.
Multiply entries over the factors. This is restriction of a tensor
product to the consistent bit strings. Outgoing rank costs at most
$|A|$ per factor and incoming rank at most $|B|$. Positivity in the
real case follows by tensoring Gram vectors.

For different passing fields $L,L'$ the factors for $(L,L')$ force
all bits to agree by \eqref{bit1}. Once the bits agree, in each
factor we either use both equalities, both tests, or one equality and
one test. Each option forces the free symbols to agree by
\eqref{bit1}--\eqref{bit3}. In the same-field case we are given the
agreement of bits. This proves the reduction. Exchanging the roles of
$P,V$ and of $a,b$ reverses the ordering of the two fields.

\subsection{Two different prime fields}\label{primes}

Take primes $p\ne q$ from the four in $\FF$ and put $m=pq$. Let
$\Gamma$ be the group of even binary vectors of length $m$ under
coordinatewise addition modulo two. On $\Gamma$ define the matrix
\[
       U(x,y)=1-\left(\sum_{i=1}^m(-1)^{x_i+y_i}\right)^{p-1}
                       \quad\text{in }\F_p .
\]
The sum is $m-2d_H(x,y)$, with $d_H$ Hamming distance. Thus $U$
passes precisely when $p$ divides $d_H(x,y)$. In expanding the
power, repeated signs cancel in pairs. Each remaining term has
even degree at most $p-1$ in the coordinate signs and gives a
rank-one matrix. If $A_0$ consists of the even vectors of weight
at most $p-1$, we obtain $\rk U\le |A_0|$, counting the constant
term. Moreover $U$ restricts to the identity on $A_0$,
since a nonzero even distance less than $2p$ cannot be divisible by
$p$. Define $V_0,B_0$ with $q$ in place of $p$. The two tests together
force distance zero since the only other possible common multiple in
the range is the odd integer $m$.

We need two maps
\[
  S_0:\{0,1\}\times B_0\longrightarrow\Gamma,\qquad
  T_0:A_0\longrightarrow\Gamma,
\]
each having image points at mutual distances greater than $2(p+q)$
for different inputs. To see this, write
$H_2(t)=-t\log_2 t-(1-t)\log_2(1-t)$. For $0<t\le1/2$,
\[
       \sum_{i\le tm}\binom mi\le2^{mH_2(t)}
\]
by multiplying the summands by $t^i(1-t)^{m-i}$ and using the
smallest possible weight. The number of inputs in each map is at
most $2\cdot 2^{mH_2(1/41)}$. Each image choice excludes at most
$2^{mH_2(4/41)}$ words. The bounds $H_2(1/41)<1/5$ and
$H_2(4/41)<1/2$ follow from
$H_2(t)\le t\log_2(e/t)$ with $e<11/4$. The product of the two
size bounds is below $2^{m-1}=|\Gamma|$. Greedy choice works
independently for each map.

Now let $A=A_0^2$ and $B=B_0^2$. For a bit and two symbols form
\[
 x_1=a_1+b_1+S_0(z,b_2),\qquad
 x_2=a_2+b_2+T_0(a_1).
\]
Pull back $U^{\otimes2}$ and $V_0^{\otimes2}$ along this map.
Ranks cannot increase. If both tests pass, $x_1,x_2$ coincide for
the two inputs. The error $a_1+b_1$ in the first coordinate has
weight less than $p+q$, so equality first recovers $z,b_2$ by
separation. The second coordinate similarly recovers $a_1$, and
then $b_1,a_2$ are determined. At fixed $z,b$, testing with
$U^{\otimes2}$ forces agreement of $a_1$ and then $a_2$ by the
identity on $A_0$. At fixed $z,a$ the test with $V_0^{\otimes2}$
forces agreement of $b_2$ and then $b_1$. This proves all three
implications.

\subsection{One prime field and the real field}

Take $w=4p$. This time $\Gamma$ is the group of even binary vectors
of length $w$ modulo the all-ones vector. Use representatives with
first coordinate zero. Thus $|\Gamma|=2^{4p-2}$. The modular test
$U$ defined as before, with $m=w$, passes at distances $0$ and
$2p$ between representatives. The rank bound is $|A_0|$ where
$A_0$ is the image of all even words of weight at most $p-1$
before normalizing. The images are distinct. Complementation preserves
divisibility by $p$, so the restriction is still an identity. For
$V_0$ use the real Gram matrix of the sign vectors divided by
$\sqrt{w}$. Its entries are $1-d_H(x,y)/(2p)$, so the two tests
together again force equality. Both zero patterns are translation
invariant in $\Gamma$.

There are $w$ elements $B_0$ on which $V_0$ restricts to the
identity. We recall the Paley construction \cite{Paley}.
The integers $t=4p-1$ here are $163,211,283,331$, all primes
congruent to $3$ modulo $4$ (trial division through $17$ suffices).
Let $\chi_2$ be the quadratic character on $\F_t$, extended by zero,
and let $H_{ij}=\chi_2(i-j)$. Its row sums are zero and
$H^\top=-H$. The sum of products of two distinct rows is $-1$,
since the ratio of the two differences runs over all field elements
except one on omitting the zero denominator. Thus
$HH^\top=tI-\on\on^\top$. Border $H-I$ by a first column and
first row of ones. The resulting rows are orthogonal, have first
entry one and have an even number of negative signs. Their binary
representatives give $B_0$.

The sum map $A_0\times B_0\to\Gamma$ is injective. A difference of
two distinct elements of $B_0$ has weight $2p$ even up to
complementation, whereas a difference from $A_0$ admits a representative
of weight at most $2p-2$.

Choose $F_0(z,a)$ in $\Gamma$ for $(z,a)\in\{0,1\}\times A_0$ so
the translates $F_0(z,a)+B_0$ are disjoint. Each choice excludes
at most $w^2$ further choices. We have
\[
 |A_0|\le 2^p(3/2)^{4p}=(81/8)^p,\qquad
 2(81/8)^p(4p)^2<2^{4p-2}.
\]
The first inequality weights the binomial expansion by $2^{-i}$.
For the second, $128/81>3/2$ and $(3/2)^{41}>128\cdot41^2$,
with the ratio $(3/2)^p/p^2$ increasing for $p\ge41$.
Thus finite greedy choice again suffices.

Put $j=2p-1$. Since $|\Gamma|$ divides $w^j$, take a map
$S_0:B_0^j\to\Gamma$ with equal fibers. For each $z,a$ choose
a permutation $\pi_{z,a}$ of $B_0^j$ by matching fibers so that
\[
       S_0(\pi_{z,a}(d))=S_0(d)+a+F_0(z,a).
\]
The two free symbols are $(a,c)\in A_0\times A_0^j$ and
$(b,d)\in B_0\times B_0^j$. Pull back the $(j+1)$-fold tensor
tests along
\[
             x=a+b+S_0(d),\qquad y=c+\pi_{z,a}(d).
\]
Joint passage fixes $x,y$. By injectivity of the sum map,
$y$ determines $c,\pi_{z,a}(d)$. Adding $S_0(\pi_{z,a}(d))$
to $x$ gives $b+F_0(z,a)$, which determines $z,a,b$ by the
disjoint translates. Now $d$ is determined. At fixed $z,b,d$
the modular test recovers $a$ from comparison in $x$ and then
$c$ from $y$. At fixed $z,a,c$ the real test recovers $d$
from $y$ and then $b$ from $x$. Tensoring gives the claimed
ranks and real positivity. This finishes the proof of
Lemma~\ref{ports}.

\section{From a finite target to a capacity law}\label{amplify}

Suppose the intermediate graphs $X_i$ have fitting matrices of rank
at most $Q$ over each of $\F_{41},\F_{83}$. We will construct them
later without any assumption that their capacities are $Q$.
The transition to final graphs preserves the set of products reaching
the rank bound. We give the details since the lower estimate in
\eqref{error} concerns even those schedules whose every positive
multiple fails to reach it.

\subsection{Exclusion at equality}

\begin{lemma}\label{join}
Let $(A_i\vee B_i)_{i=1}^n$ be joins. In one field suppose the
two sides have fitting matrices of ranks at most $k_i$ and strictly
less than $k_i$, respectively. In a code of size $\prod_i k_i$
in their strong product, every word uses only the $A_i$ sides.
\end{lemma}

\begin{proof}
For each letter at site $i$, take a row $r$ and column $c$ in
dimension $k_i$ from the common dimension factorization described
above. We can arrange that all columns for $B_i$ lie in a proper
subspace $W_i$, by padding. The associated tensor rows $r_x$ and
columns $c_x$ for words $x$ in the code give $r_xc_y=\delta_{xy}$.
As their number is the whole dimension, these are dual bases and
\[
                      \sum_x c_xr_x=I.
\]
Fix $i$ and let $E$ be the partial sum over words using $B_i$.
For any invertible matrix $S$ at that site replace the column and
row of each letter of $B_i$ by $Sc$ and $rS^{-1}$. Products within
each side are unchanged, and the join imposes no restriction across
the sides. Thus the new full sum is still the identity. All terms
outside $E$ are unchanged, so the new partial sum equals $E$.

After this change the image of $E$ lies in $SW_i$ tensored with
the remaining factors. One can place $SW_i$ inside each coordinate
hyperplane in turn. Intersecting the resulting tensor subspaces
gives zero. But $E$ fixes every original column included in its sum.
All these columns are nonzero, so no word of the indicated kind
exists. Repeat for every $i$.
\end{proof}

There are two fixed graphs $D_*,B_*$ with fitting ranks at most
$\delta,\beta$ over $\F_{41}$ such that
\begin{equation}\label{pairs}
 \alpha(B_*)=\beta,\quad \alpha(D_*\bs B_*)=\delta\beta,\quad
 \text{$D_*$ has fitting rank $<\delta$ over $\F_{83}$.}
\end{equation}
Use the matrices in Section~\ref{primes} with $p=83,q=41$.
On their common input set define $B_*$ by confusability precisely
where $V$ passes, and $D_*$ by simple complementation. Set
$\delta=2|A|$ and $\beta=|B|$. At fixed $z,a$, all choices of
$b$ form an independent set in $B_*$ by \eqref{bit3}. The rank
bound for $V$ proves optimality. These sets give a cover of $D_*$
by $\delta$ disjoint cliques, with fitting matrix given by equality
of clique indices. Also $P$ fits $D_*$ by \eqref{bit1} and has rank
at most $\delta/2$ in its field. Finally all diagonal pairs in
$D_*\bs B_*$ are independent since any two different inputs separate
in one of the two graphs. There are $\delta\beta$ such pairs, meeting
the product bound.

\subsection{The uniform construction}

\begin{prop}\label{amp}
Given $X_i,Q$ as above and $C\ge2$, there are connected graphs $G_i$
of diameter at most two with a common integer $K\ge2$ satisfying
\eqref{common} and \eqref{error}, such that for every $a$ of length $n$,
\[
              \alpha(G[a])=K^n\quad\Longleftrightarrow\quad
              \alpha(X[a])=Q^n .
\]
Each $G_i$ has a fitting matrix of rank $K$ over $\F_{41}$.
\end{prop}

\begin{proof}
Choose a positive integer $m$ with
$\gamma=\delta/(\delta+m\beta)\le1/(4C^2)$. Form
\begin{align*}
 J_i&=(\delta X_i)\vee (QD_*),&
 J'_i&=(\beta X_i)\vee(QB_*),\\
 G_i^0&=J_i\sqcup mJ'_i,& K&=Q(\delta+m\beta).
\end{align*}
In the first field $\F_{41}$ the corresponding rank bounds for
$J_i,J'_i,G_i^0$ are $\delta Q,\beta Q,K$. For a word on a prescribed
list of colors, the pattern chooses at each site $J_i$ or one of the
$m$ separate copies of $J'_i$. Words in different patterns separate.
Within a pattern choosing the first option $j$ times, the capacity
bound on a code is
\[
                    (\delta Q)^j(\beta Q)^{n-j}.
\]
Summing this over the patterns gives $K^n$.

Given a code of size $Q^n$ on the original $X_i$ list, use it in
every pattern, independently choosing any of the $\delta$ or $\beta$
copies at each site. Different copy choices separate automatically.
Conversely, equality in the sum forces equality in every pattern.
In the all-first pattern the rank bounds over $\F_{83}$ are $\delta Q$
on each first side and strictly smaller on the other side by
\eqref{pairs}. Lemma~\ref{join} excludes the other sides altogether.
Splitting by all $\delta^n$ copy indices therefore gives $Q^n$ words
in each class, since no class can have more. This gives the equivalence
for $G_i^0$.

For a lower bound independent of the schedule, take every pattern
with $j\le n-j$. Pair each $J_i$ site with a different $J'_{i'}$ site.
Use the diagonal code of \eqref{pairs} in each pair with $Q^2$ free
copy choices. In unpaired sites take independent sets in $QB_*$ of
size $Q\beta$. This meets the pattern bound regardless of the colors.
The missed proportion of the total bound is at most
\[
 \sum_{j>n/2}\binom nj\gamma^j(1-\gamma)^{n-j}
       \le 2^n\gamma^{n/2}\le C^{-n}.
\]
At a fixed positive schedule apply this to $ka$ and take $k$th
roots as $k$ tends to infinity. Together with the rank bound this
proves \eqref{common}. The empty product gives the same assertion
directly.

Adjoin one vertex adjacent to all others to each $G_i^0$. Replacing
every occurrence of the new vertex by a fixed old vertex of that
color preserves every separating coordinate and hence the size of any
code. All independence numbers under consideration are unchanged.
Duplicating the row and column for that old vertex gives a fitting
matrix, whose rank must reach $K$ by \eqref{common} on a single use.
The diameter is at most two.
\end{proof}

The pairing step is the finite-code construction of
\cite{Chen,Goel,Shah}. It works with different colors in a pair
because the two complementary graphs are chosen once independently
of the input system.

\section{The intermediate graph alphabet}\label{letters}

We now give the graphs $X_i$ of Proposition~\ref{amp}. Fix the rules
of Section~\ref{rules}. Put $h=|\mathcal P|$ and work in the free
group on $\mathcal P$, with identity $1$. We reduce all conditional
words in advance, since adjacent inverse steps cancel in both
models. Fix a radius $r\ge2$ at least their maximum length. Write
$\Win_j$ for the ball of radius $j$ in reduced word length and set
\begin{equation}\label{pairsset}
 W=\Win_r,\qquad
 \mathcal I=\{(u,v)\in W^2:u^{-1}v\in W\}.
\end{equation}
Prefixes and inverses of words in $W$ belong to $W$. We have
$(w,w),(1,w)\in\mathcal I$ for all $w\in W$. Only selected products
within the ball will be needed. There is no relation among the
generators other than those forced on the indicated label spaces.

\subsection{Arrays, tags and records}

At every displacement in $\Win_{r+1}$ a letter displays a label
and a tag. A tag has two slots, called $\B,\Cs$. The alphabet in
each slot consists of a blank $\blank$, a symbol $\Ls$ and all
members of a cyclic group $T$ of prime order greater than
$2|W|+2|\mathcal I|+3$. Reserve pairwise different elements
\[
                  \D,\quad a_{uv},\quad b_{uv}
                              \qquad ((u,v)\in\mathcal I)
\]
of $T$. These elements are called markers when used singly. Assign
to each unordered pair of different elements of $T$ a label in $W$
so that for each $w\in W$ its pairs form a connected graph on $T$.
Indeed give each $w$ its own nonzero difference modulo sign. All
pairs with that difference give a spanning cycle since the order is
prime. Assign residual pairs to $1$.

The \emph{patch} is the tuple of labels at $1$ and at every positive
generator $g\in\mathcal P$. We admit only letters whose patch obeys
\eqref{trans} at its center. For every identity $(A,w)$ activated by
the central label we require the tag at $w$ to equal the central tag
in both slots. The letter belongs to $X_i$ when the central label has
color $i$. Each alphabet is nonempty by the dummy convention, using
constant tags. A patch contains no tags. Its definition includes the
successor labels even when the central label by itself distinguishes
all the colors.

For a displacement $d$ of length at most one, its window is the array
of labels and tags at $dw$ indexed by $w\in W$, reducing products.
The letter has an outgoing and an incoming port for each generator.
The records at these ports are the following ordered pairs of windows.
\[
\begin{array}{c|cc}
   &\text{first window at}&\text{second window at}\\ \hline
 \text{outgoing }g&1&g\\
 \text{incoming }g&g^{-1}&1
\end{array}
\]
Thus the two records along a directed edge of an ordinary realization
will be identical, both written in the orientation of that edge.
We use $o$ for a possible record. For each $g$ take the finite set of
all records that can occur on either port of that generator.

Assign distinct primes $p_{g,o}$ to the generator-record pairs. Write
$M_g=\prod_o p_{g,o}$. For each record fix a bijection
\begin{equation}\label{components}
        [M_g]\ \longrightarrow\ [p_{g,o}]\times[M_g/p_{g,o}].
\end{equation}
Use the same bijection for the two orientations of a port. A port
carries an independently chosen symbol $\sigma\in[M_g]$. We call
the two entries of its image in \eqref{components} the first and
second components. Their interpretation depends on the record.

For $Z$ in Lemma~\ref{ports} use all triples $(g,o,\sigma)$. With
the resulting $R$, give every port a further free symbol $q\in[R]$.
The entire port index is $((g,o,\sigma),q)$. Apart from the
restrictions already specified on the displayed array there is no
consistency requirement within a letter. In particular, all port
symbols are free before forming a code. Let $N$ be the size of the
two-slot tag alphabet and put
\begin{equation}\label{Q}
       M=\prod_g M_g,\qquad Q_0=R^h M,\qquad Q=NQ_0.
\end{equation}

\subsection{Five tests}

For letters of the same graph call them confusable if at least one
of the following field tests passes. In the test for $L\in\FF$ require
that all corresponding outgoing ports pass $O_L$, and all corresponding
incoming ports pass $I_L$. These are comparisons between two letters
at the same site. Additional requirements depend on the field.
\begin{enumerate}
\item For $\F_{41}$ and $\F_{83}$, require equality of the central
tags and of every outgoing $\sigma$.
\item For $\F_{53}$, require equal central tags. At each port with the
same record in both letters require equality of the first component
of $\sigma$ if outgoing, and of the second if incoming.
\item For $\F_{71}$, do as for $\F_{53}$, exchanging first and second.
\item Over $\R$, require equal outgoing $\sigma$ values and the
absence of all detections below.
\end{enumerate}
We use symmetric comparisons throughout. The relation includes the
diagonal. Its restriction to distinct letters gives the graph edges.

We adapt the marker comparisons of Goel \cite{Goel} to labeled windows.
We detail the real test. A change compares symbols in the same slot
of the two letters at the same displacement. In a change from a
blank to a nonblank or conversely, the \emph{side} is the letter
carrying the nonblank. Unless a displacement is given the comparison
is at the center. Each detection is sufficient to make the real test
fail.
\begin{description}
\item[Two group elements.] At $w\in W$, detect a change between
two different group elements in either slot when their unordered
pair has label $w$. For $w=1$ require in addition that the two patches
agree. These are the only detections of group versus group.
\item[Paired changes.] Detect a central $\blank$ versus $a_{uv}$
change in $\B$ unless there is a $\blank$ versus $b_{uv}$ change
in $\Cs$ at $u^{-1}v$ on the opposite side. For a central
$\blank$ versus $b_{uv}$ change in $\Cs$, use the reverse exception
in $\B$ at $v^{-1}u$.
\item[Joint detection.] Detect the two changes $\blank$ versus
$a_{uv}$ in $\B$ at $u$ and $\blank$ versus $b_{uv}$ in $\Cs$
at $v$ if they are on opposite sides and the patches agree.
\item[An auxiliary symbol.] Detect a central $\blank$ versus $\Ls$
change unless the other slot has a $\blank$ versus $\D$ change at
some displacement in $W$. Detect a central $\D$ versus $\Ls$ change
unless the other slot has a blank versus any nonblank change somewhere
in $W$.
\item[The distinguished marker.] Detect a central $\blank$ versus
$\D$ change if and only if the patches agree.
\item[Other changes.] Detect all other kinds of central changes.
This covers a pair only when its kind and slot were not covered by
a preceding central rule. In particular no failed condition in one
of the preceding rules is overridden here.
\end{description}

The distinguished-marker rule is the modification that will identify
a common basis for all site readings. In an ordinary realization
the patches being compared at a given site are always equal. In the
converse it is crucial that a change from the completely blank array
to a single $\D$ can transmit patch equality.

\begin{lemma}\label{upper}
The graphs $X_i$ have fitting matrices of rank at most $Q$ over
$\F_{41}$ and $\F_{83}$. For letters with fixed central tag, the
rank bound is $Q_0$ in these fields. Thus a code on any list of
$n$ colors has size at most $Q^n$.
\end{lemma}
\begin{proof}
In either field multiply the $2h$ port matrix entries and the
equality indicators for central tag and all outgoing $\sigma$ values.
A nonzero entry passes the corresponding field test, and diagonal
entries are one. This is a pullback of a tensor product, with rank
bounded by
\[
        (\rk O_L\,\rk I_L)^h N\prod_g M_g\le R^h NM .
\]
Fixing the central tag removes its factor. Taking products proves
the last assertion.
\end{proof}

Call a code reaching $Q^n$ \emph{full}.

\subsection{Ordinary permutations give full codes}

Suppose we have an ordinary realization on the list of sites.
Freely choose one tag at every site, and one pair $(\sigma,q)$ for
each directed edge $i\to ig$, independently for all $i,g$. Fill each
array by following the given permutations and their inverses, and
put the same pair at both ends of each edge. Labels at the centers
come from the given realization. All conditional tag requirements
are met by \eqref{loop}. The two ends carry the same ordered record,
since going from $ig$ to $igg^{-1}w$ reads exactly $iw$.
By \eqref{Q}, these choices give $Q^n$ different words, as all
central tags and outgoing choices can be read off.

\begin{lemma}\label{forward}
These words form a code.
\end{lemma}

\begin{proof}
Suppose two chosen words admit a passing field at each site, and
fix one such field at each. Along an edge, the two comparisons, one
outgoing and one incoming, are on the same pair of port indices.
A switch of fields therefore forces the entire record and both free
symbols to agree, by Lemma~\ref{ports}.

If a central tag changes at $x$, the field at $x$ must be real.
Every site reached from $x$ by a word of length at most $r$ must
also use the real field. Indeed, the first switch along such a path
would be on an edge in whose window the change at $x$ occurs.
This works on a backward edge as well because both endpoint windows
are part of the record.

A $\blank$ versus $\D$ change is impossible since the patches agree.
For a $\blank$ versus $a_{uv}$ change in $\B$ at $x$, absence of a
central detection implies the opposite change with $b_{uv}$ in $\Cs$
at $xu^{-1}v$. At the site $xu^{-1}$, which uses the real field,
these are exactly the two changes of the joint detection. The same
argument with $v^{-1}$ treats $\blank$ versus $b_{uv}$ in $\Cs$.
A $\blank$ versus $\Ls$ change would require a $\blank$ versus $\D$
change elsewhere. This exhausts the possible exceptions to detection
of a change in blank status. Hence blank status agrees everywhere.

A $\D$ versus $\Ls$ change now cannot escape detection. For any
change between group elements at $x$ with unordered pair labeled
$w$, the real test at $xw^{-1}$ detects it, since the patches agree
if $w=1$. Every remaining kind of central change is detected directly.
Thus all tags agree.

The labels were fixed, so all records agree between the two words.
Along an edge whose fields coincide, the outgoing equality determines
$\sigma$ for the fields of orders $41,83$ and the real field. For
orders $53,71$, the two ends together determine both components
in \eqref{components}. Once $\sigma$ agrees, equal-field passage
forces $q$ to agree by Lemma~\ref{ports}. Switches already force this.
Both words therefore have identical data everywhere.
\end{proof}

\section{Matching records in each codeword}\label{records}

Take a full code $\mathcal C$ on $n\ge1$ prescribed sites. The
permutations used to produce the code in Lemma~\ref{forward} are no
longer available. We have to find structure in a family of words
known only to be mutually distinguishable.

\begin{lemma}[Record balance]\label{balance}
In every word in $\mathcal C$, for every $g,o$, the number of
outgoing ports of type $(g,o)$ equals the number of incoming ports
of that type.
\end{lemma}

\begin{proof}
For a word $X$ let $m_{g,o}(X)$ be its outgoing count minus its
incoming count, and put
\[
             \eta(X)=\prod_{g,o}p_{g,o}^{\,m_{g,o}(X)}.
\]
Fix the whole central tag array, namely one two-slot tag for each
of the $n$ sites. Make independent uniform guesses for each site,
port and possible record of the component tested by $\F_{53}$.
A word survives if its actual component at every port is the
guessed one for its own record. For an outgoing and incoming
port in direction $g$ with respective records $o,o'$, the probability
factor is
\[
       \frac{1}{p_{g,o}}\frac{p_{g,o'}}{M_g}.
\]
Consequently the retention probability of $X$ is
$M^{-n}/\eta(X)$. Among survivors, when two corresponding records
coincide the required components agree. The tag conditions also hold.
The tensor of the port matrices alone therefore restricts to the
identity on the survivors. Indeed if an off-diagonal entry were
nonzero the two words would pass the field test at every coordinate.
There are at most $R^{hn}$ survivors.

Taking expectations, multiplying by $M^n$ and summing over all
$N^n$ central arrays gives
\[
                 \sum_{X\in\mathcal C}\eta(X)^{-1}\le Q^n.
\]
The reversed guesses over $\F_{71}$ instead give
$\sum_{X\in\mathcal C}\eta(X)\le Q^n$. Since the code is full and
$s+s^{-1}\ge2$ for every positive $s$, equality requires
$\eta(X)=1$ for every word. The primes are distinct, so all
exponents vanish.
\end{proof}

For each word $X$ separately, match outgoing and incoming ports with
equal $g,o$ by any bijection. Thus we have permutations of the sites,
one for each $g$, depending on $X$. Write $i\cdot_X w$ for travel
by the word $w$ using those permutations and their inverses. No
matching of the $\sigma,q$ symbols is needed here.

\begin{lemma}[Window consistency]\label{window}
For $w\in W$, the displayed label and tag of $X$ at displacement
$w$ from $i$ equal the central label and tag at $i\cdot_X w$.
\end{lemma}

\begin{proof}
Proceed by reduced word length, the assertion being tautological at
length zero. If $w=g w'$ begins with a positive generator, the
second window of the matched pair identifies the data at $gw'$
with the data at $w'$ from the next site. If $w=g^{-1}w'$, the
first window of the matched pair ending at $i$ gives the same
conclusion with the inverse permutation. Apply induction.
\end{proof}

In particular if a given slot is nonblank at just one central site
$x$, then for any fixed displacement $w\in W$ there is exactly one
site $i$ from which the marker is seen at $w$. This follows because
$i\mapsto i\cdot_X w$ is a permutation. Moreover
\begin{equation}\label{reversepath}
         i\cdot_X w=x\quad\Longleftrightarrow\quad
         x\cdot_X w^{-1}=i.
\end{equation}
For a word with no markers at all, blank displays do not reveal where
a specific path ends. We will use single markers precisely for that
purpose.

\subsection{Many orthonormal bases from one code}

By Lemma~\ref{upper}, for each central array there are at most
$Q_0^n$ words. There are $N^n$ possible arrays and their total size
is $Q^n$, so every central array occurs exactly $Q_0^n$ times.
Now fix the outgoing $\sigma$ at every site and direction.
Use unit Gram vectors of the real port matrices, tensoring over all
ports at all sites. Their tensor dimension is at most $R^{hn}$ by
Lemma~\ref{ports}. Pad the space to dimension
\[
                            \ell=R^{hn}
\]
and complexify, writing $H_0$ for this space. Two distinct words
with nonorthogonal Gram vectors must admit at least one detection
in the real test. Otherwise they would pass this test at every site.

For a central array all unspecified slots below are blank. An array
with two specified slots is allowed to place them at the same site.
We use the following families of arrays.
\begin{enumerate}
\item The entirely blank array.
\item A single marker from $T$, in either slot at any site.
\item Two markers, one in each slot, of types
$(\D,\D),(\D,\Ls),(\Ls,\D)$ in that order of slots.
\end{enumerate}

\begin{lemma}\label{basis}
For each listed array at the fixed outgoing symbols, the word vectors
constitute an orthonormal basis of $H_0$.
\end{lemma}

\begin{proof}
The central slots coincide between any two words in the given
array. In each slot there is at most one nonblank symbol, so
Lemma~\ref{window} excludes changes between distinct group elements
even at displaced sites. The double arrays never have the paired
values needed for a joint detection. No other displaced detection
is permitted. Therefore all distinct vectors are orthogonal. For
each array this gives the upper bound $\ell$ at each of the $M^n$
choices of outgoing symbols. Since $M^n\ell=Q_0^n$ and this many
words occur, the bound holds with equality for every choice.
\end{proof}

A basis vector retains the word that produced it within that basis.
We can therefore define a projection by any predicate on words of
the basis, using its indicator as diagonal. The next elementary
observation explains the use of detections in comparisons between
two bases.

\begin{lemma}[Comparison of diagonal readings]\label{mixed}
Let $A,B$ be diagonal operators in two respective orthonormal bases.
If on every nonorthogonal pair from the two bases the corresponding
diagonal entries agree, then $A=B$. If $\Gamma$ is a projection
diagonal in both bases and the comparison holds only between vectors
in its image, then $A\Gamma=B\Gamma$.
\end{lemma}

\begin{proof}
Take mixed matrix entries of $A-B$. Each is the inner product of
the two basis vectors times the difference of the two entries,
using the matrix convention $x^*(A-B)y$. In the restricted assertion
apply the same argument on the range, which is spanned in both
bases by the selected vectors. Both products vanish on the
orthogonal complement.
\end{proof}

\section{Marker comparisons and a common basis}\label{markers}

\subsection{Single markers and inversion}

For the single $\B$ marker $a\in T$ at $x$, consider the projection
on $H_0$ recording the event
\begin{equation}\label{event}
        \text{the marker at $x$ occurs at $w$ from $i$}.
\end{equation}
It is defined in the corresponding basis of Lemma~\ref{basis}.
For two values of $a$ whose pair has label $w$, the only possible
detection between the two bases is the change of group elements at
displacement $w$. Indeed the central tags differ only by that pair,
and the other slot is entirely blank. Thus for any nonorthogonal
cross pair, both words see their respective markers at $w$ from
one and the same site. By uniqueness of that site,
\eqref{event} agrees for every $i$. Lemma~\ref{mixed} and connectivity
of the pairs with label $w$ prove independence from $a$. Denote the
projection by $P_{\B}(w,i,x)$, and define $P_{\Cs}(w,i,x)$ likewise.

For the special case $w=1$ the detection additionally requires
equality of patches at $x$. Following a path in the connected graph
of pairs labeled $1$, the same argument shows that all projections
reading the patch at the marked site in a given slot are independent
of the marker value. This last comparison concerns entire patches,
including the positive successors.

\begin{lemma}[Reversal]\label{reversal}
For $w\in W$,
\[
            P_{\B}(w,i,x)=P_{\Cs}(w^{-1},x,i).
\]
\end{lemma}

\begin{proof}
Begin with the basis with a single $\D$ in $\B$ at $x$. Insert
$\Ls$ in $\Cs$ at $i$ to get a second basis. In comparing these two
bases the only possible detection is the central change from blank
to $\Ls$ at $i$. If the occurrence of $\D$ at displacement $w$ from
$i$ differed between the words, the other slot there would have
a blank versus $\D$ change, disabling this detection. Thus the
indicator is the same on nonorthogonal pairs, so it defines the
same projection in the second basis.

Next change that $\Ls$ to $\D$. The only possible detection is
again the indicated central change, and disagreement of the same
indicator disables it. Hence in the double-$\D$ basis the event
still gives $P_{\B}(w,i,x)$. Starting instead with $\D$ in $\Cs$
at $i$ and inserting first $\Ls$ then $\D$ at $x$ in $\B$ gives
$P_{\Cs}(w^{-1},x,i)$ in the same double basis. The two events
there are identical by \eqref{reversepath}. This proof also applies
when $i=x$.
\end{proof}

\subsection{A joint comparison}

Let $(u,v)\in\mathcal I$. Compare the single-marker bases with
$a_{uv}$ in $\B$ at $x$ and $b_{uv}$ in $\Cs$ at $y$, respectively.
By reversal the projection
\begin{equation}\label{gam}
 \Gamma=P_{\Cs}(u^{-1}v,x,y)=P_{\B}(v^{-1}u,y,x)
\end{equation}
is diagonal in both bases. On its range the two individual central
detections are disabled. Indeed in the first word the $\B$ marker
is seen at $v^{-1}u$ from $y$, and in the second word the $\Cs$
marker is seen at $u^{-1}v$ from $x$. They are on opposite sides.
There is no comparison of distinct group elements within one slot.
Thus only the joint detection remains available.

For any nonorthogonal pair of vectors in this range, there is a
single site from which the first word sees its $\B$ marker at $u$
and the second word sees its $\Cs$ marker at $v$. The patches there
must coincide. In particular Lemma~\ref{mixed} gives
\begin{equation}\label{joint}
              P_{\B}(u,i,x)\Gamma=P_{\Cs}(v,i,y)\Gamma
              \qquad\text{for each }i .
\end{equation}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Latex,thick,every node/.style={font=\small}]
\node[draw=ink,circle,minimum size=9mm] (i) at (0,0) {$i$};
\node[draw=ocean,circle,minimum size=9mm] (x) at (-2.9,2.1) {$x$};
\node[draw=rust,circle,minimum size=9mm] (y) at (2.9,2.1) {$y$};
\draw[->,ocean] (i)--node[left,above] {$u$} (x);
\draw[->,rust] (i)--node[right,above] {$v$} (y);
\draw[->,rust] (x) to[bend right=12] node[below] {$u^{-1}v$} (y);
\draw[->,ocean] (y) to[bend right=12] node[above] {$v^{-1}u$} (x);
\node[ocean, left=2mm of x] {$\B:a_{uv}$};
\node[rust, right=2mm of y] {$\Cs:b_{uv}$};
\end{tikzpicture}
\caption{The horizontal tests define the common range in
\eqref{gam}. The joint detection imposes a common origin $i$
and a common patch there. Each color in the diagram uses its own
word's permutations. The three names of sites may coincide.}
\label{fig:joint}
\end{figure}

Take $u=v=w$ and $x=y$. Then $\Gamma=I$, so the two slots give
the same projections $P(w,i,x)$. With $w=1$ we also get equality of
the patch projections between the two slots at the site itself.
Together with the single-marker comparisons this defines one reading
of a patch at each site, at this stage in the bases marking that
site. These projections are defined on $H_0$.

\subsection{The block unitaries}

On $\HH=H_0^{\oplus n}$ form the block matrix
\[
                      T_w=(P(w,i,x))_{i,x=1}^n .
\]
For fixed $x$, projections down the column are orthogonal and sum
to $I$ by uniqueness of the appearance site in the basis marked at
$x$. The same holds along rows by Lemma~\ref{reversal}. In particular
$T_w$ is unitary. For example the $(i,j)$ block of $T_wT_w^*$ for
$i\ne j$ is a sum of zero products from separate columns, while the
diagonal blocks are row sums. We have
\[
                 T_1=I,\qquad T_{w^{-1}}=T_w^* .
\]
Substitute \eqref{gam} into \eqref{joint} and sum over $x$. The
left side is the $(i,y)$ block of $T_uT_{u^{-1}v}$ and the right
side is $P(v,i,y)$ times a column sum. Thus
\begin{equation}\label{relT}
                    T_u T_{u^{-1}v}=T_v
                     \qquad ((u,v)\in\mathcal I).
\end{equation}
For each nonempty reduced word $v$ in the ball take $u$ to be the
prefix omitting its last letter. The pair belongs to $\mathcal I$.
Induction proves that $T_v$ is the product of the corresponding
generator matrices in travel order. Define $U_g=T_g^*$, giving
$U_w=T_w^*$ for the forward action on every word in $W$.

For any function $z$ on labels, use $Z_{g,i}$ for the diagonal
reading of $z$ on the successor at $g$ in the patch at $i$.
Use $Z_{1,i}$ for the central reading. The relevant bases are
single-marker bases at $i$. We claim
\begin{equation}\label{patch}
             Z_{g,i}P(g,i,j)=P(g,i,j)Z_{1,j}.
\end{equation}
Indeed use \eqref{gam} for $(u,v)=(1,g)$ and $(x,y)=(i,j)$.
The projection $\Gamma=P(g,i,j)$ is diagonal in both bases.
On its range the joint detection must occur at $i$. Its patch
agreement says that the first word's reading at $g$ equals the
second word's reading there. By Lemma~\ref{window} in the second word,
this equals the central reading at $j$. Lemma~\ref{mixed} proves
\eqref{patch}, including zero on the complementary subspace since
$\Gamma$ commutes with the corresponding diagonal operators.

Write $Z_g$ and $Z_1$ for the resulting block diagonal operators.
Equation \eqref{patch} gives
\[
                    Z_g=T_gZ_1T_g^*=U_g^* Z_1U_g .
\]
Using indicators of labels for $z$ at the center defines the
projections $P_l$. In each block the central label and the readings
at all positive generators are jointly diagonal in a basis marking
that site. Every patch is allowed. Thus if $(l,l')\notin R_g$ we
have $P_lU_g^*P_{l'}U_g=0$, which yields
$P_{l'}U_gP_l=0$ and proves \eqref{utrans}.

For an activated identity $(A,w)$ at $i$, use one marker at $i$.
On the central subspace of labels in $A$, the tag restriction forces
the marker to occur also at $w$ from $i$. Hence $P(w,i,i)$ is the
identity there. The other entries in row $i$ kill that subspace.
Applying $T_w^*$ to a vector supported on that subspace at site $i$
therefore fixes it. Taking the direct sum proves \eqref{uloop}.

\subsection{Why the same basis reads every count}

The patch argument so far allows a different basis at each $i$.
Now compare the all-blank basis with the one bearing $\D$ in $\B$
at $i$ and no other marker. In this comparison there can be no
change between group elements, no paired or joint detection, and no
$\Ls$ change. The only possible detection is the central blank versus
$\D$ change at $i$. By the distinguished-marker rule this requires
the patches at $i$ to coincide. Every nonorthogonal pair therefore
has the same patch there. Lemma~\ref{mixed} identifies all patch
projections at $i$ with readings in the all-blank basis.

The all-blank basis is independent of $i$. Call its vectors $h_j$.
The projections $P_l$ are diagonal in this basis simultaneously at
every site. In the $i$th summand they select precisely the central
labels of the corresponding blank word at $i$, of the prescribed
color. Each block row and column of $T_g$ sums to $I$, so $U_g$
fixes every vector $(h,\ldots,h)$, $h\in H_0$. In particular
the $e_j$ of Theorem~\ref{transfer} are fixed and give
\eqref{read}. They have squared norm $n$.

\begin{proof}[Completion of the proof of Theorem~\ref{transfer}]
The upper rank bounds of Lemma~\ref{upper} allow the construction
of Proposition~\ref{amp}. An ordinary realization gives a full code
by Lemma~\ref{forward}. In the reverse direction the proposition
gives a full code for the intermediate graphs to which the preceding
argument applies. Removing the zero projections of the extra labels
leaves the same operator relations for the original system.
\end{proof}

This proof does not extract label counts from traces averaged over
the code. For every basis index $j$ separately it extracts a complete
integral histogram, while retaining the same unitary operators for
all indices. In particular, disjoint choices made in two independent
constraints will still have to use the same underlying histogram.

\section{Exact semilinear constraints}\label{semilin}

We next turn the simultaneous readings into a way of imposing
conditions on counts. Equality of two counts is straightforward by
mapping one class onto another. The first issue is how to require a
single site of one class to be present when an arbitrarily large
number of sites of another class are used.

\subsection{A conditional positivity test}

Color the sites of a finite typed list red, blue or neutral, with
counts $r,b,c$. We seek exactly the implication
\begin{equation}\label{start}
                       b>0\quad\Longrightarrow\quad r>0 .
\end{equation}
The rules below use only extra flags, three permutations and one
conditional identity. Their operator implication holds on every
common fixed vector, including when the class of red labels has
positive rank but zero mass on that vector.

\begin{lemma}\label{red}
There is a finite system such that every typed list satisfying
\eqref{start} admits an ordinary realization. In any operator
realization a common fixed vector with zero red mass has zero blue mass.
\end{lemma}

\begin{proof}
Distinguish some blue sites as exceptional, and mark an equal number
of red sites, implementing this equality by a permutation exchanging
the classes and preserving their complement. Declare all red and
all nonexceptional blue sites active. Use two more permutations,
with forward unitaries $U,V$, preserving this set and its complement.
On the active set impose
\begin{equation}\label{squaring}
                  VU=U^2V
\end{equation}
by the word traveling along $U,V,U^{-1},U^{-1},V^{-1}$, using
the names of the unitaries also for the corresponding directions.
Give each active label a parity bit. Require $U$ to reverse parity
at every blue source in the active set. There is no parity
restriction on $V$.

Let a common fixed vector have zero red mass. By Lemma~\ref{onto}
its exceptional mass is zero. Its active component $\zeta$ is fixed
by $U$ and supported entirely on blue labels. On the active
subspace $U$ is conjugate to $U^2$. Squaring must therefore permute
its finite spectrum. In particular $-1$ cannot occur, since the
forward orbit of $-1$ never returns to it. Let $J$ be the diagonal
sign given by the parity bit there. For each active blue label,
applying $U$ sends its space to the opposite parity. By linearity
\[
                      UJ\zeta=-JU\zeta=-J\zeta.
\]
Thus $J\zeta=0$, and $\zeta=0$. This proves the claimed implication.

Conversely with no blue sites we can take no exceptions and all
permutations trivial. Otherwise $r>0$. If $r+b$ is even, exchange
one exceptional blue with one marked red, keeping that red active.
If $r+b$ is odd, take no exceptions. The active size $m$ is odd.
Identify these sites with $\Z/m\Z$ in a cyclic order with a red
site last. Take $U$ to advance by one and $V$ to double the index.
Both are permutations, and doubling after advancing is the same
as advancing twice after doubling. Give the linear list alternating
parities. The only edge which may violate alternation starts at
the last, red site. On inactive sites extend $U,V$ by identities.
This also handles $m=1$.
\end{proof}

There is a reason for imposing \eqref{squaring} only on the active
part. If an exceptional blue were forced to alternate in the same
cycle, even total sizes would obstruct the construction. The exchange
avoids that obstruction without allowing any exceptional mass in
the forbidden case.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Latex,thick]
\foreach \i in {0,...,4}{
 \pgfmathtruncatemacro{\bit}{mod(\i,2)}
 \node[draw=ocean,fill=ocean!7,circle,minimum size=10mm] (n\i)
 at ({90-72*\i}:1.62) {$\bit$};
}
\node[draw=rust,fill=rust!10,circle,minimum size=10mm] at (n4) {$0$};
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/0}
  \draw[->,ink] (n\i) to[bend left=16] (n\j);
\node[left=2mm of n4,rust] {\small red};
\node[align=left,anchor=west] at (2.45,0)
 {$U:i\mapsto i+1$\\[4pt]$V:i\mapsto2i$\\[4pt]$i\in\Z/5\Z$};
\end{tikzpicture}
\caption{One red site permits an odd active cycle. The numbers are
parity bits and the arrows depict $U$. The only equal-bit edge
leaves the red site.}
\end{figure}

\subsection{Reading block multiplicities}

A \emph{type} is an underlying label before adding any flags. It may
itself be hidden from the visible colors. For a finite list of types
indexed by $1,\ldots,d$, write the joint count vector as $a$.

\begin{prop}[Hidden counts]\label{hidden}
Let $S$ be a semilinear additive submonoid of $\N^d$. There are
extra labels and permutation rules, independent of the length, such
that the following hold.
\begin{enumerate}
\item A nonempty type list has an ordinary realization if its count
vector belongs to $S$.
\item If the masses of the refined labels on a fixed vector are
integers, then the vector of its type masses belongs to $S$.
\end{enumerate}
The assertions continue to hold when the rules are superimposed on
additional data as in Remark~\ref{refinement}.
\end{prop}

\begin{proof}
Use a presentation
\[
 S=\bigcup_{j=1}^m\left(b_j+\sum_{k=1}^{r_j}\N p_{jk}\right).
\]
Delete zero periods. For each nonzero $b_j$ and each period $p_{jk}$
introduce a separate block type. Even identical vectors in different
parts of the presentation have distinct block types. The block for
a vector $v$ is a word of length $|v|$ with the prescribed type counts.
Give its positions distinct serial numbers. Refine each site by the
choice of a block type and one serial position in it, with its original
type as required by the word.

One permutation advances the serial position cyclically in each
block type. By Lemma~\ref{onto} the position masses of a fixed vector
are the same within that type. Each is an integer by hypothesis.
Write $s_j$ for the common position mass of the block $b_j$ if present
in the presentation, and $t_{jk}$ for that of $p_{jk}$. These are
multiplicities, since a block of type $v$ with common mass $t$
contributes $tv$ to the vector of type masses.

For each nonzero $b_j$ apply Lemma~\ref{red} independently. Red
means all positions of the block $b_j$ and blue means all positions
of its periods, the other positions being neutral. All these blocks
have positive length, so
\begin{equation}\label{block}
            (\exists k\ \ t_{jk}>0)\quad\Longrightarrow\quad s_j>0
                       \qquad (b_j\ne0).
\end{equation}
If $s_j>0$, the contribution of this $j$ is the sum of
$b_j+\sum_k t_{jk}p_{jk}$ and $s_j-1$ further copies of $b_j$.
All belong to $S$. With no base used, \eqref{block} forces zero
contribution. For $b_j=0$ the sum of periods is already in that
linear set. Additivity and $0\in S$ now give the second assertion.

Conversely a positive point in $S$ has one of the displayed
representations. Partition the given list by the required occurrences
of every type in that representation. Cycle each copy of each block
separately and impose the positivity systems by their ordinary
realizations. Distinct tests have distinct extra labels and
permutations, so the same sites support all of them. If there are
no nonzero block types the construction forbids every positive list,
as desired.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:a}]
Use the types as visible colors. Apply Theorem~\ref{transfer} to
Proposition~\ref{hidden}. A nonzero vector in $S$ gives an ordinary
realization, so is exact. Conversely an exact nonzero schedule has
a reading $e_j$ whose label masses are all integers. Its type vector
is exactly the given schedule by the fixed colors. Apply the second
part of the proposition. The empty product is exact and belongs to
$S$ by hypothesis. Every construction is finite and effective.
\end{proof}

\subsection{What changes in three channels}\label{threecase}

For \eqref{three}, write $e_1,e_2,e_3$ for the standard basis vectors.
Use a first base $e_3$ with period $e_1$, a second independent base
$e_3$ with period $e_2$, and a third base $2e_3$ with periods
$e_1,e_2,e_3$. Include a zero singleton. The third component covers
every schedule with at least two copies of the third color. At third
count one, exactly one of the first two bases can be present. The
corresponding period is then available and the other is forbidden.
At third count zero all periods are forbidden. These assertions refer
to the same integral histogram, which is essential when the third
count is one.

To compare with \cite[Proposition 10.5]{Ganz}, call a monoid
\emph{affine} here if it is finitely generated. Consider tests
$U\cup(A+M)$ where $U\subseteq M$ are affine submonoids of $\N^3$
and $A\subseteq M$ is finite. The monoid \eqref{three} cannot be a
finite intersection of such tests. We include the reason.

Suppose a test contains \eqref{three}. Its ambient $M$ contains a
positive multiple of each of $e_1,e_2$. Indeed to generate all
$(x,0,1)$, at most one generator of positive third coordinate can
enter and all generators used have zero second coordinate. Unbounded
$x$ forces a positive multiple of $e_1$. Exchange coordinates for
the second ray. If $e_3\in A+M$, then $(k,k,1)\in A+M$ for all
multiples $k$ of some positive integer. Otherwise $e_3\in U$.
If $U$ contains positive multiples along both rays, use them with
$e_3$ in $U$. In the remaining case suppose $U$ has no positive
multiple of $e_1$, after an interchange if necessary. The same
finite generation argument shows only finitely many $(k,0,1)$
belong to $U$. For large $k$ these points belong to $A+M$, and
adding $ke_2\in M$ works on all large multiples of one step.
In every case the test admits $(k,k,1)$ along such multiples.
Taking a common multiple for finitely many tests contradicts
\eqref{three}.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[scale=.57]
\foreach \z in {0,1,2}{
\begin{scope}[xshift=\z*7.45cm]
\draw[very thin,black!18] (0,0) grid (5,5);
\foreach \x in {0,...,5}{
\foreach \y in {0,...,5}{
\fill[black!22] (\x,\y) circle (.09);
\ifnum\z=2 \fill[ocean] (\x,\y) circle (.135);\fi
}}
\ifnum\z=1
\foreach \x in {0,...,5}{\fill[ocean] (\x,0) circle (.135);
\fill[ocean] (0,\x) circle (.135);}
\fi
\fill[ocean] (0,0) circle (.135);
\draw[-{Latex},ink] (-.3,-.32)--(5.55,-.32) node[right] {$x$};
\draw[-{Latex},ink] (-.32,-.3)--(-.32,5.55) node[above] {$y$};
\node at (2.5,-1.22) {$z=\z$};
\end{scope}}
\end{tikzpicture}
\caption{Sections of \eqref{three}. The dark lattice points are exact.
Every section after the third is also full.}
\end{figure}

\section{Changing the visible counts}\label{positions}

\subsection{Effective linear constraints}

We record some elementary closure facts to specify precisely which
auxiliary variables are used. Finite intersections, linear images
under nonnegative integral matrices, linear preimages and coordinate
projections preserve semilinearity. Boolean combinations of linear
equalities and inequalities and existential quantification over
$\N$ are effective by Presburger arithmetic \cite{GS}. One can
obtain a semilinear presentation from a formula by enumerating finite
presentations and checking equivalence in the decidable theory.
Existence of an equivalent presentation guarantees termination. Thus
no complexity bound for quantifier elimination is needed.

For the existential constraints occurring here, a direct reason for
semilinearity is useful. Nonnegative solutions of $Ax=0$ with integral
$A$ form a finitely generated monoid. Indeed their nonzero minima
in the coordinatewise order are finite by Dickson's lemma, and any
nonzero solution can be reduced by a nonzero minimum. For
$Ax=b$ take the finite list of minimal solutions, now including zero
when it occurs. Every solution differs from a minimum below it by
a homogeneous solution. The finiteness assertion follows because
every infinite sequence of nonnegative integers has an infinite
nondecreasing subsequence, and one may extract successively in
each of finitely many coordinates. Adding nonnegative slacks and
equating linear parametrizations reduces systems and intersections
to these observations. In particular, for an integral form $L$,
\[
              \{0\}\cup\{x\in\N^k:L(x)>0\}
\]
is a semilinear monoid even though the defining inequality is strict
off zero.

The word \emph{monoid} is essential in applying
Proposition~\ref{hidden}. A test such as $x=1$ is semilinear but
cannot be imposed by that proposition on an unrestricted count.
In Section~\ref{grid} a special section will be isolated within a
larger additive predicate.

\subsection{Merging colors and using several positions}

Suppose types $i$ map to visible colors $\pi(i)$. Given the finite
rules on the refined labels, use $\pi(i)$ as the graph color from
the outset in Theorem~\ref{transfer}. An ordinary realization on a
list of the hidden types gives an exact schedule on its visible list.
Conversely the fixed readings have underlying type counts $a$ with
$\pi_*a$ exactly equal to the visible counts. In particular, if the
ordinary direction works for all admissible type vectors and the
operator direction forces admissibility of every such reading, this
constructs the image monoid. The condition is existential on the
entire histogram. Selecting independent hidden counts at different
constraints would give an invalid converse.

Sometimes a schedule of length $n$ must supply a fixed multiple of
$n$ sites. Let $L$ be a positive integer. For each visible color
$i$ prepare position colors $(i,s)$ for $1\le s\le L$. Apply the
transfer to these colors with output graphs $Y_{i,s}$ and common
base $K_0$. Set
\begin{equation}\label{bundle}
               G_i=\mathop{\boxtimes}_{s=1}^L Y_{i,s}.
\end{equation}
The schedule $a$ now evaluates the original transfer at exactly
$a_i$ occurrences of each $(i,s)$. The first position of each
occurrence can carry input data, and the others can supply auxiliary
space. No ordering of sites needs to be enforced. Indeed permuting
the $Ln$ factors identifies the graphs of the two products. Thus
the new base is $K_0^L$ and the relative deficit is at most
$C^{-Ln}\le C^{-n}$. Tensoring the fitting matrices gives the desired
rank. Two vertices of the product can be joined by a path of length
at most two by moving in all factors simultaneously, allowing a
coordinate to wait. This also works if position colors are reused
among different products and the resulting counts are added.

\begin{example}[A hidden split]\label{hidex}
Suppose the hidden counts $(u,v,w)$ must satisfy
$u\le\sqrt{2}v$ and $v\le\sqrt{3}w$. Merging the last two
gives the condition
\[
 b\ \ge\ \left\lceil a/\sqrt2\right\rceil+
       \left\lceil\left\lceil a/\sqrt2\right\rceil/\sqrt3\right\rceil
                    \qquad (a,b)=(u,v+w).
\]
Indeed the smallest feasible $v$ is the first ceiling, and giving
all remaining budget to $w$ tests feasibility. The limiting slope
is $1/\sqrt{2}+1/\sqrt{6}$, but the exact rule requires both
roundings. This illustrates what the merging clause of
Theorem~\ref{thm:b} will give.
\end{example}

\section{An arithmetic test for a positive embedding}\label{embed}

Fix a real algebraic linear form $f$ in $d$ variables. We want
finite rules that recognize its sign on the count vector of an
arbitrarily long list. A difficulty is that a nonzero value can be
very small even when the length is large. We will allow a variable
number of rows of auxiliary sites but bound their total length by
a fixed multiple of the length of the list.

\subsection{Expanding one coordinate}

Choose a number field $E\subset\R$ containing all coefficients of
$f$. Let $r=[E : \Q]$ in this section. Choose a primitive element
$\theta$ of $E$ that is an algebraic integer, multiplying a
primitive element by a positive integer if necessary. We may use
the order $\Z[\theta]$ with basis $1,\theta,\ldots,\theta^{r-1}$.
In the rational case use the one-element basis $1$. The needed
elementary facts on embeddings and the primitive element theorem
are recalled, for instance, in \cite[Chapter I]{Neukirch} for
number fields and \cite[Chapter V]{Lang} for algebraic extensions.

Let $L$ be the real linear extension on $\R^r$ of evaluation in
the chosen embedding. Its restriction to $\Z^r$ is injective
because the basis is rationally independent. Choose a common positive
denominator $D$ and integral columns $v_i$ so that
\begin{equation}\label{x0}
        x_0=\sum_i a_i v_i,\qquad L(x_0)=D f(a).
\end{equation}
The evaluation map at all embeddings, taking one complex coordinate
per conjugate pair, gives a real linear isomorphism
\[
           \Psi\colon\R^r\longrightarrow\R^{r_1}\times\C^{r_2},
                    \qquad r_1+2r_2=r.
\]
The Vandermonde matrix on the distinct conjugates of $\theta$
is nonsingular, and the omitted coordinates follow by conjugation.
Use the chosen embedding first, and put
$p=\Psi^{-1}(1,0,\ldots,0)$. Thus $L(p)=1$.

\begin{lemma}\label{expand}
There exist an integral $r$-by-$r$ matrix $N$, constants
$\lambda>1$ and $0<\rho<1/2$, and $A>0$ such that
\begin{align}
             LN&=\lambda L,\qquad Np=\lambda p,\label{dominant}\\
 \norm{N^j x_0-\lambda^j L(x_0)p}_1
             &\le A |a|\rho^j\qquad (j\ge0).\label{contract}
\end{align}
They can be chosen effectively from $f$.
\end{lemma}

\begin{proof}
For arbitrarily large positive integers $q$ one can approximate
$qp$ by integral columns with arbitrarily small absolute error.
Indeed, given $k$, put the fractional parts of
$0,p,\ldots,k^rp$ into the $k^r$ equal half-open boxes in the unit
cube. Subtracting two in the same box gives $q\ge1$ with error
less than $1/k$ in maximum norm. If the resulting differences stay
bounded along a sequence $k\to\infty$, some positive multiple of
$p$ is already integral and all its multiples suffice. Otherwise
use an unbounded subsequence.

For a sufficiently close approximation to $qp$ with $q$ large,
the algebraic integer corresponding to the integral column has
selected value $\lambda>1$ and all other conjugate coordinates of
modulus less than $1/2$. Take $N$ to be its multiplication matrix
on the order. This matrix is integral, and $\Psi$ converts its
action into coordinatewise multiplication. Choose $\rho$ strictly
between the largest other modulus and $1/2$, taking that largest
modulus as zero if there are no other coordinates. The assertion
follows on changing back to the original basis. The constant $A$
can be taken to bound the product of the norm of $\Psi^{-1}$ and
the largest norm of the nonselected coordinates of $\Psi v_i$,
with compatible maximum and sum norms.

For effectiveness one can enumerate elements of the order until
the strict inequalities on the conjugates hold, isolating roots
of the defining polynomial and comparing real algebraic numbers.
A primitive element and representations of the coefficients can
also be found by enumeration with exact algebraic equality tests.
One may instead start by supplying the number field and embedding.
All norm upper bounds used here can be enlarged to rational bounds.
\end{proof}

\subsection{A terminal alphabet}

Choose a closed simplicial cone $Q_+$ with integral generators in
$\R^r$ such that $p$ belongs to its interior and $L$ is strictly
positive on $Q_+\setminus\{0\}$. For example choose a small simplex
about $p$ in the affine hyperplane $L=1$ with $p$ in its relative
interior. Perturb the vertex rays to rational rays. Linear
independence, positivity of their $L$ values and positivity of the
coordinates of $p$ in the ray basis persist under sufficiently small
perturbations. Clear the denominators. In dimension one choose the
ray on which $L$ is positive.

Let $B$ be a finite generating list of nonzero lattice points for
$Q_+\cap\Z^r$. To obtain it, include the chosen integral ray vectors.
From any nonnegative real combination giving an integral point,
subtract the integer parts of its coefficients times those vectors.
The remainder is a lattice point of a bounded parallelepiped.
Include all nonzero such remainders. This argument also shows how
to construct $B$ by finite enumeration. Put
\[
                       b_*=\min_{b\in B}L(b)>0.
\]
Every expression of $x\in Q_+\cap\Z^r$ as a sum from $B$ has at most
$L(x)/b_*$ summands. This bound holds even when an element of $B$
has negative coordinates.

\subsection{Why shrinking rows suffice}

For $x_0$ from \eqref{x0}, put $x_j=N^jx_0$. Suppose first
$n=|a|>0$ and $L(x_0)>0$. Fix $H>0$ so large that the closed
$1$-norm ball of radius $A/H$ about $p$ is contained in $Q_+$.
Take $s$ to be the first integer $j\ge1$ such that
\begin{equation}\label{stopping}
                       \lambda^j L(x_0)\ge Hn\rho^j.
\end{equation}
This integer exists because $\lambda/\rho>1$. At the stopping
index, divide \eqref{contract} by the positive left side of
\eqref{stopping}. The resulting normalized vector lies in the ball,
so $x_s\in Q_+$ and $x_s\ne0$.

\begin{lemma}\label{space}
There is a constant $B_0\ge1$, independent of $a$, with
\[
                    \norm{x_j}_1\le B_0 n\rho^j
                         \qquad (0\le j\le s).
\]
In particular $2^s\le B_0 n$.
\end{lemma}
\begin{proof}
For $1\le j<s$ the selected term is smaller than the threshold.
When $s>1$, the selected term at stopping exceeds the previous
selected term by the factor $\lambda$, so is bounded by
$H(\lambda/\rho)n\rho^s$. For the initial step and a possible
first-step stop use $L(x_0)\le n\max_i |L(v_i)|$. Together with
\eqref{contract} these bounds give, for instance,
\[
 B_0=1+A+\norm{p}_1(\lambda/\rho)\max\{H,\max_i |L(v_i)|\}.
\]
The nonzero integral vector $x_s$ has norm at least one.
Now use $\rho<1/2$.
\end{proof}

Choose a fixed integer $B_1$ larger than $1$, $B_0$ and
$B_0\norm L/b_*$, where $\norm L$ is the norm dual to the sum norm.
Set
\[
       t_j=2^{s-j}\left\lceil B_1n/2^s\right\rceil
                       \qquad(0\le j\le s).
\]
These integers give exact halvings $t_{j-1}=2t_j$ and
\begin{equation}\label{rowlen}
        t_j\ge B_1n2^{-j},\qquad
        \sum_{j=0}^s t_j < 2(B_1+B_0)n .
\end{equation}
For the second inequality sum the geometric sequence and use
$2^s\le B_0n$. The initial row of length $t_0$ carries the $n$
input letters with vectors $v_i$, padded by zeros. In the intermediate
rows use signed coordinate unit vectors and zeros summing to $x_j$.
In the terminal row use members of $B$ and zeros summing to $x_s$.
The bound on $B$-summands and Lemma~\ref{space} show these alphabets
suffice at the displayed lengths.

If $L(x_0)=0$, then $x_0=0$ by injectivity on the lattice. Use just
two rows of lengths $2n,n$ with the second row all zero. Individual
nonzero vectors in the initial row are allowed to cancel.
This is why testing only signs of individual letters would not give
even the weak inequality.

\subsection{Finite carries for signed matrices}

Call a cyclic row of length $t$ an ordered list indexed by
$0,\ldots,t-1$ with successor modulo $t$. We need to enforce
$x_j=N x_{j-1}$ using only finitely many data at a time.

\begin{lemma}[Balanced ordering]\label{prefix}
For vectors in a fixed finite alphabet a multiset of length $t\ge1$
and total $x$ has an ordering in which every prefix of length $k$
has sum within a fixed distance of $kx/t$, independently of $t$.
\end{lemma}

\begin{proof}
Treat different letters with identical vectors separately if desired.
For a letter of positive multiplicity $m$ assign its copies times
$1/m,\ldots,m/m$. Sort all letters by time, breaking ties arbitrarily.
At a nonempty prefix ending at time $u$ the count of that letter
differs from $um$ by at most one. If there are $q$ possible letters,
$|k-ut|\le q$. Writing $D_0$ for the maximum norm of their vectors,
the difference of the vector sum from $ux$ is at most $qD_0$, and
$\norm{ux-kx/t}_1\le qD_0$. The empty prefix needs no estimate.
\end{proof}

Use this ordering in each row separately, writing $z_j(i)$ for its
vectors. For $j>0$ impose the cyclic carry rule
\begin{equation}\label{carry}
 g_j(i+1)-g_j(i)=
      N\big(z_{j-1}(2i)+z_{j-1}(2i+1)\big)-z_j(i).
\end{equation}
Starting at zero, take the prefix sums of the right side. The means
cancel because $2t_j=t_{j-1}$ and $x_j=Nx_{j-1}$. If the prefix
bound in Lemma~\ref{prefix} is $D_1$ for all the alphabets, the
resulting integral vectors are bounded in sum norm by
$(\norm N_1+1)D_1$, with the induced operator norm. The last sum
is zero so the wrap obeys \eqref{carry}. We can therefore choose
one finite symmetric box of carries for every input.

\section{Checking algebraic cuts in the operator model}\label{cuts}

We translate the preceding witnesses to finite rules. The converse
will use no assumption that a genuine sequence of layers can be
read from an optimal code.

\subsection{The local rules}

Use a pool of $R_1n$ sites, with $n$ distinguished input sites
of specified types, where the integer $R_1$ exceeds both $3$ and
$2(B_1+B_0)$. All other sites may be used as needed. The rules use
two permutations with forward actions $U,V$.

An active site is \emph{initial} or \emph{later}, and independently
\emph{continuing} or \emph{terminal}. Initial sites must continue.
Input sites are initial and have their vector $v_i$. Other initial
sites carry zero. Later continuing sites have zero or a signed
coordinate unit vector. Terminal sites carry zero or a member of
$B$. Inactive sites have zero. All these descriptions can be made
part of a finite label. The relations are as follows.
\begin{enumerate}
\item $U$ preserves activity and each row status. Continuing
sites alternate between a first and a second slot. Both store an
ordered pair of vectors. The site vector must be its indicated
component and the step from first to second preserves the stored pair.
\item Each later site stores a predecessor pair $(v',v'')$ and
a carry $g$ in the finite box. If its own vector is $z$, then
the carry of its $U$-successor must be $g+N(v'+v'')-z$.
\item $V$ maps later sites onto first slots of continuing pairs,
with the stored predecessor pair equal to the pair at the target.
On all later sites require the conditional identity
\begin{equation}\label{double}
                          VU=U^2V .
\end{equation}
\end{enumerate}
The predecessor pair and the continuing pair of a later continuing
site are distinct items of data. All constraints on a pair of labels
are placed in the transition relation of the appropriate permutation.

The rows of Section~\ref{embed} give an ordinary realization whenever
$f(a)\ge0$. Use cyclic successor for $U$ in each row, keeping unused
sites fixed. Map a later row to the first slots of its predecessor
row by $i\mapsto 2i$. This matches the stored pairs. The identity
\eqref{double} holds including the cyclic wrap. All first slots
are covered exactly once. Extend on the complement by a bijection
to the remaining targets. The auxiliary bound \eqref{rowlen}
leaves enough sites. The labels on the first row are ordered by
Lemma~\ref{prefix}, which is possible on the physical list by assigning
its cyclic order accordingly.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Latex,thick,scale=.88]
\foreach \i in {0,...,7}{
\pgfmathtruncatemacro{\p}{mod(\i,2)}
\ifnum\p=0
\node[draw=ink,fill=ink!10,minimum width=.93cm,minimum height=.65cm] (a\i) at (1.3*\i,2) {$\i$};
\else
\node[draw=ink,minimum width=.93cm,minimum height=.65cm] (a\i) at (1.3*\i,2) {$\i$};
\fi}
\foreach \i in {0,...,3}{
\node[draw=ocean,minimum width=.93cm,minimum height=.65cm] (b\i) at (2.6*\i,0) {$\i$};
\pgfmathtruncatemacro{\k}{2*\i}
\draw[->,ocean] (b\i)--node[right] {$V$} (a\k);}
\draw[->,rust] (b1)--node[above] {$U$} (b2);
\draw[->,rust] (a2) to[bend left=40] node[above] {$U^2$} (a4);
\node[anchor=east] at (-.75,2) {\small earlier};
\node[anchor=east] at (-.75,0) {\small later};
\end{tikzpicture}
\caption{First slots are shaded. The carry at a later site sees both
vectors of the corresponding pair through its stored label. Only
the arrow to the first slot needs a vertical permutation.}
\end{figure}

\subsection{A positive functional on all horizontally fixed vectors}

For any class $A$ and vector $h$ let
\[
          X_A(h)=\sum_{l\in A}z(l)\norm{P_lh}^2,\qquad
          X(h)=X_{\LL}(h),
\]
where $z(l)$ denotes the site's vector. Write $P$ for the later
projection and $T=PV^*$. This map is a contraction. Let $H_U$
be the fixed space of $U$.

\begin{lemma}\label{shrink}
For every $h\in H_U$ one has $Th\in H_U$ and
\[
                  X(Th)=N X_{\rm continuing}(h).
\]
\end{lemma}
\begin{proof}
The projection $P$ commutes with $U$ by Lemma~\ref{onto}.
Taking adjoints of $VUP=U^2VP$ gives
\[
              U^*Th=PV^*U^{-2}h=Th.
\]
On the later class, the outgoing carry is a function of the source
label. Each possible value specifies the corresponding incoming
carry class, and its total weighted mass on the $U$-fixed vector
$Th$ is unchanged. The sum of the right side of \eqref{carry},
weighted by label masses of $Th$, is therefore zero. This gives
\[
             X(Th)=N\sum_{v',v''}(v'+v'')
                      \norm{P_{\rm later,\,(v',v'')}Th}^2 .
\]
For each predecessor pair the projection on the right is supported
on $P$. Its mass on $PV^*h$ equals the mass of the first slots of
that pair on $h$, by the rule for $V$ and Lemma~\ref{onto}. The
second slots have that same mass on $h$ by the rule for $U$.
All continuing slots are included exactly once in this calculation.
\end{proof}

Since inactive vectors are zero, it follows that for every $h\in H_U$,
\begin{equation}\label{iterate}
    L(X(h))=L(X_{\rm terminal}(h))+\lambda^{-1}L(X(Th)).
\end{equation}
The terminal term is nonnegative. Iterating to depth $k$ contributes
a remainder of absolute value at most
\[
            \lambda^{-k}\max_l|L(z(l))|\norm h^2 .
\]
It tends to zero, proving $L(X(h))\ge0$ for every such $h$.
In particular take the initial projection of any of the vectors
$e_j$ from \eqref{read}. It belongs to $H_U$ and its vector sum is
precisely $x_0$ from the input counts of that reading. Thus $f(a)\ge0$.
This argument also works when the pool is a reducing summand for
the two actions. No sequence of ordinary rows, nor a bound on its
potential length, was assumed in proving soundness.

\subsection{Strict signs}

Use the weak inequality together with a separate semilinear test for
a nonzero signed coordinate of $x_0$. A direct global union of the
sign cases might fail to be additive, so we use several lists. Give
each input a choice of sublist indexed by a coordinate $k$ and sign
$\epsilon\in\{-1,1\}$. For that sublist impose
\begin{equation}\label{strict}
               a'=0\quad\text{or}\quad
           \epsilon\left(\sum_i a'_i v_i\right)_k>0 ,
\end{equation}
where $a'$ is its vector of input counts. This is a semilinear
monoid constraint. On each sublist separately impose the weak
inequality by the preceding construction. For every nonempty sublist
the integral vector in \eqref{strict} is nonzero. Injectivity of $L$
on the lattice upgrades the weak inequality to strict positivity.
The sum of all the sublists therefore has strictly positive value
if the input is nonempty. Conversely a strictly positive input may
be placed entirely in one sublist by choosing a nonzero coordinate
and its sign. No requirement is imposed on an empty input.

\subsection{Simultaneous tests and identification of positions}

\begin{proof}[Proof of Theorem~\ref{thm:b}]
Use one common $R_1$ exceeding all the row-space bounds. For each
visible color prepare $R_1$ positions as in \eqref{bundle}. The sites
in position one are the input sites. A label there chooses a hidden
type mapping to that visible color. All other positions are auxiliary.
If a visible color has no preimage, forbid input labels there, using
the dummy convention for local nonemptiness.

For each form independently partition the sites into pools, one
for a weak inequality and one per signed coordinate for a strict
inequality. In the strict case the input sites of each pool are the
corresponding sublist. Require each pool to have total size $R_1$
times its input count. These are homogeneous linear equalities.
Together with membership of the total input vector in the original
semilinear monoid and the constraints \eqref{strict} where needed,
they give a single semilinear additive monoid on the refined label
counts. Indeed each is a preimage under an additive count map and
all retain zero. Proposition~\ref{hidden} imposes them with additional
flags and generators. Run the row rules of each pool on its own
generators, preserving its complement.

For any admissible hidden vector, place the input labels with the
correct visible counts. For each form one pool suffices. The remaining
pools may be empty. Realize the rows for each chosen pool, allowing
each auxiliary site to be used for every form independently. Refine
the labels by the count constraints. This yields an ordinary
realization on exactly $R_1 n$ sites.

Conversely a full code has a simultaneous reading on precisely that
list. By Proposition~\ref{hidden}, the input histogram is in the
original monoid and obeys the pool and signed-count relations.
The corresponding $e_j$ projects into each pool as a fixed vector
for its actions. Its initial projections there give all the weak
inequalities by \eqref{iterate}, and \eqref{strict} gives all the
strict ones on the nonempty input. Since it is the same $j$ throughout,
there is a single admissible hidden vector with the designated visible
image. The case $n=0$ is automatic. The graph products
\eqref{bundle} finish the proof with one common integer base.
\end{proof}

\section{A continued fraction with a finite prefix test}\label{words}

The preceding argument used a single fixed expansion. To reach the
number $\tau_A$ in Theorem~\ref{thm:c} we allow different expansions
at successive levels. Their order must follow a specified infinite
word. We must verify the entire prefix of the word without storing
an unbounded string in a label. In this section we build a finite
arithmetic test and describe the exact lattice generators that it
will control.

\subsection{A nonnegative integer score}

Recall the substitution $\sigma(0)=01,\ \sigma(1)=10$. A nonempty
binary word $b_0\cdots b_j$ is a prefix of $t$ if and only if
$b_0=0$ and the word equals the prefix of length $j+1$ of
$\sigma(b_0)\cdots\sigma(b_j)$. Necessity follows from $\sigma(t)=t$.
Conversely at each index $i>0$ the equality determines the bit from
the strictly earlier index $\lfloor i/2\rfloor$ by copying for an even
index and complementing for an odd one. The recursion and initial bit
determine the entire word.

Give each bit an annotation specifying whether to append its whole
image, only the first bit of its image, or the empty word. Require
a run of whole images, possibly empty, followed by at most one
single bit and then only empty images. Require also that the first
input bit be zero. These rules are recognized by a finite automaton.
For example its initial state checks the first bit, and after reading
that bit the state need only distinguish whether the cut has occurred.
Record on a symbol its entering and leaving state, allowing only
legal transitions. A sequence of such symbols is \emph{admissible}
if the first state is initial, adjacent states match, and the last
leaving state accepts a nonempty word.

Read two strings along the admissible sequence. One consists of the
input bits and one of the appended strings. The second is a prefix of
the concatenation of all images. When the strings agree, equality
in particular fixes the length of the cut. The preceding recursion
then proves that the input is a prefix of $t$. Conversely every
nonempty prefix of $t$ has such an annotation by cutting at the
input length.

\begin{lemma}\label{score}
For the finite alphabet of annotated symbols with states there are
integer matrices $D_s$ and fixed integer vectors $u$ (row) and $v$
(column) such that the score
\begin{equation}\label{scoreeq}
                    uD_{s_0}\cdots D_{s_j}v
\end{equation}
is a nonnegative integer. For an admissible sequence it vanishes
precisely when the two strings agree.
\end{lemma}

\begin{proof}
Encode a bit string in base three, using digit $1$ for a zero and
digit $2$ for a one. Encode the empty string by zero. This is
injective even across lengths. On appending a fixed string of length
$k$ and code $d$ the operation on the code is $x\mapsto 3^kx+d$.
Let $X,Y$ be the two codes and take the row
\[
                    (1,X,Y,X^2,XY,Y^2).
\]
For each symbol both codes undergo fixed affine substitutions with
integer coefficients. Expanding the six resulting expressions gives
a matrix $D_s$ acting on the right of the row. Take $u=(1,0,0,0,0,0)$
and $v=(0,0,0,1,-2,1)^\top$. The score is exactly $(X-Y)^2$.
\end{proof}

Let $\norm D_\infty$ denote maximum absolute row sum, the operator
norm for the maximum norm on columns. Choose any integer $A\ge2$
with
\begin{equation}\label{chooseA}
                         A>\max_s\norm{D_s}_\infty .
\end{equation}
All the matrices of the score are independent of $A$. The inequality
will allow the score to be distributed across many sites, one
bounded column per site, and will also control the contribution of
arbitrarily long histories.

\subsection{Unimodular changes of slope}

Let $e=(1,0)^\top$ and put
\[
 B(c)=\begin{pmatrix}c&1\\1&0\end{pmatrix},\qquad
 M_i=B(A+i)B(A+1-i)\quad (i=0,1).
\]
Both $M_i$ are strictly positive integral matrices with determinant
one, and every column sum is at least $A+1$. Write
\[
             P_j=M_{t_0}\cdots M_{t_{j-1}},\qquad P_0=I.
\]
In this section slope means second coordinate divided by first
coordinate, with the positive vertical ray at infinity. The action
of $B(c)$ on slopes is $x\mapsto1/(c+x)$.
The digits of the product through $j$ two-letter blocks are
$A$ plus the bits of
$\sigma(t_0)\cdots\sigma(t_{j-1})$, the first $2j$ bits of $t$
after subtracting $A$. Thus $P_j e$ has slope the convergent
through those $2j$ digits.

These slopes start at zero and increase strictly to $\tau_A$.
For completeness $M_i e$ has strictly positive slope, and $P_j$
acts by an increasing fractional linear map since it has determinant
one. The interval between the two column rays of $P_j$ contains
the limit and shrinks to a singleton. In the normalization by sum
of coordinates its width is the absolute determinant divided by the
product of the column sums, at most $(A+1)^{-2j}$. Both column
slopes are bounded once $j\ge1$. This also proves convergence without
an error estimate for the continued fraction. The value is
transcendental by \cite{Queffelec}.

For each $i=0,1$ choose a finite nonempty set $\mathcal B_i$ of
nonzero integral generators of the lattice points in the closed cone
between $e$ and $M_i e$. The bounded parallelepiped argument in
Section~\ref{embed} applies directly. Here we can even take
\[
       \mathcal B_i=\{e\}\cup
       \{(\lceil r(A+i)\!+\!r/(A+1-i)\rceil,r)^\top:
                                  1\le r\le A+1-i\}.
\]
Indeed for $d=A+i$ and $c=A+1-i$ we have $M_i e=(dc+1,c)^\top$.
At any fixed nonnegative second coordinate $y$ the least first
coordinate in the cone is $dy+\lceil y/c\rceil$. Subtracting a
multiple of $(dc+1,c)^\top$ reduces $y$ to a residue modulo $c$.
The remaining horizontal excess is a multiple of $e$.

\begin{lemma}\label{seeds}
The monoid of schedules $(a,b)$ with $b\le\tau_A a$ is generated
by the vectors
\[
                       P_j w,\qquad
                  j\ge0,\quad w\in\mathcal B_{t_j}.
\]
For each nonzero schedule a sum with just one value of $j$ suffices.
\end{lemma}
\begin{proof}
These vectors lie between the rays of $P_j e$ and $P_{j+1}e$,
hence satisfy the inequality. A nonzero integral point on the
prescribed side has slope strictly smaller than $\tau_A$ by
irrationality. Its slope lies between two successive rays, allowing
equality with an endpoint. Pull it back by $P_j^{-1}$. This inverse
preserves integrality by determinant one. The point obtained lies
in the corresponding seed cone. Decompose it there and apply $P_j$.
\end{proof}

The inverse in this lemma is the reason no denominator or block
multiplier occurs at an individual schedule.

\section{Realizing the continued fraction digits}\label{packets}

The ordinary realization for $P_jw$ consists of a terminal word
with counts $w$ and $j$ preceding rows of increasing sizes. A
packet in a larger row encodes one letter of the next, smaller row.
The operator converse cannot assume that such a finite stack is
present. We therefore specify every local relation and then analyze
the transported color and score vectors.

\subsection{Labels and permutations}

Use two positions per visible color as in \eqref{bundle}. The
first positions are \emph{initial} and have internal color 1 or 2
given by the actual color. Second positions are \emph{later} or
unused. Later sites may have either internal color, independently
of their position color. Initial and later sites together are
\emph{active}. An active site is \emph{continuing} or \emph{terminal}.
An initial site may already be terminal.

Each active site carries an annotated symbol $s$ including its
two states as in Section~\ref{words}, and an integral column $z$
of the same size as $v$, with $\norm z_\infty\le L_0$. Here $L_0$
is a fixed integer at least one and at least $\max_s\norm{D_s v}_\infty$.
The initial symbol must have initial entering state and a terminal
symbol must have an accepting leaving state. Each later site
additionally records a preceding symbol with states, whose leaving
state must be the current entering state. Impose the single global
equality
\begin{equation}\label{zeroscore}
                           \sum_{\rm initial} uz=0 .
\end{equation}
This is homogeneous linear in the finite label counts, so
Proposition~\ref{hidden} applies.

The horizontal permutation $U$ preserves active versus unused,
initial versus later, continuing versus terminal, the full symbol
and, on later sites, the preceding symbol. It acts according to
the following rules.
\begin{enumerate}
\item At terminal sites with symbol $s$ and input bit $i$, choose
a seed $w\in\mathcal B_i$. Fix in advance a word of internal color
counts $w$. Cycle serial positions of this word, preserving the
seed type. Set $z=D_s v$ at the first position and $z=0$ at all
others.
\item At continuing sites with symbol $s$ and bit $i$ use packets
of a parent color $c\in\{1,2\}$ and bounded parent column $z'$.
Fix a word of internal color counts $M_i e_c$ where $e_c$ denotes
the $c$th coordinate vector. Write $\ell_{s,c}$ for the length of
this word. The packet label records its serial position, $c,z'$,
and a complete list of bounded columns, one per position, with
\begin{equation}\label{packet}
                         \sum_{\rm packet} z=D_s z'.
\end{equation}
The site must have its indicated color and column. Along the
packet the data agree and the serial number advances. A last
slot is followed by a first slot, possibly of a different type.
\end{enumerate}

The packet condition is feasible for \emph{every} allowed parent
column. Indeed
$\norm{D_s z'}_\infty\le \norm{D_s}_\infty L_0
\le\ell_{s,c}L_0$. For each coordinate one can split that integer
into $\ell_{s,c}$ integers in $[-L_0,L_0]$ by using summands of
one sign and possibly zeros. Assign the coordinates independently.
The packet length and all alphabets are fixed even though a row may
have arbitrarily many packets.

A permutation $V$ carries later sites onto first slots of continuing
packets. The preceding symbol of the later site is the symbol of
the packet. Its own internal color and column are the packet's
parent data $c,z'$. These correspondences hold in both directions
as in Lemma~\ref{onto}. On later sites of internal color $c$
and preceding symbol $s$ impose
\begin{equation}\label{vary}
                            VU=U^{\ell_{s,c}}V .
\end{equation}
Only the source color determines the exponent. The color can
change under $U$. All rules have finite length.

\subsection{Ordinary witnesses}

Fix a generator $P_jw$ of Lemma~\ref{seeds}. Choose an admissible
annotation of $t_0\cdots t_j$ with score zero. Form the terminal
cycle for $w$. Working backwards through the symbols, replace
each letter of the later row by a packet at the preceding symbol.
Choose its columns as above. Concatenate these packets in the cyclic
order of that later row. Use cyclic successor for $U$. When $j=0$
the terminal cycle itself is the initial row.

Map each later site by $V$ to the first slot of its packet in the
preceding row. Moving one step along the later row advances by the
length of the source packet in the earlier row. Thus \eqref{vary}
holds including at cyclic wrap. Complete the partial bijection on
the unused domain and range. Here and below, unused second positions
can be fixed horizontally. Since every packet has length at least
two, the total number of sites after the initial row is strictly
less than its length, so there are enough second positions.

By construction, the initial row has color vector $P_jw$ and
column sum $D_{s_0}\cdots D_{s_j}v$. Thus \eqref{zeroscore}
holds. For a sum of generators take disjoint realizations, placing
all their initial sites at first positions and all later sites
in the second positions of the combined list. The remaining
positions are unused. The count constraint \eqref{zeroscore}
still holds, so Proposition~\ref{hidden} supplies its auxiliary
flags. This proves the ordinary implication in Theorem~\ref{thm:c}.

\subsection{Moving horizontally fixed vectors between rows}

Restrict to the active subspace and take there the space $H$ of
vectors fixed by $U$. A class preserved horizontally has a projection
commuting with $U$ and thus reducing $H$. For a symbol $s$ let
$E_s$ be the continuing part with symbol $s$ in $H$, and $J_s$
the later part with preceding symbol $s$ in $H$. Here and below
the same notation for a class and its projection is used when
the space is clear. Let $\widehat J_s$ be the corresponding later
projection in the original operator space before taking fixed vectors.
Define
\[
             T_s h=\widehat J_s V^*h\qquad(h\in E_s).
\]
The distinction between the two projections is needed because the
site colors need not be horizontally preserved.

\begin{lemma}\label{bij}
$T_s$ maps $E_s$ bijectively onto $J_s$.
\end{lemma}
\begin{proof}
Use $Q_c$ for the internal color $c$ part of $\widehat J_s$ on
the original space. Taking the adjoint of the relation
$VUQ_c=U^{\ell_{s,c}}VQ_c$ and applying to $h\in E_s$ gives
\[
            Q_c U^* V^* h=Q_c V^* U^{-\ell_{s,c}}h=Q_c V^*h.
\]
Summing over $c$ and using horizontal preservation of
$\widehat J_s$ shows that $T_s h$ is fixed.

For $g\in J_s$ form
\begin{equation}\label{reconstruct}
               h=\sum_{c=1}^2\sum_{k=0}^{\ell_{s,c}-1}U^k VQ_c g .
\end{equation}
The summands are on the indicated serial positions with symbol $s$.
Upon applying $U$, the terms beyond the last positions sum to
$\sum_c VU Q_cg=VU g=Vg$, precisely the sum on the first positions.
Thus $h\in E_s$. Its first-slot part is $Vg$, so $T_s h=g$.
Finally if $T_s h=0$, its first-slot part is zero by the matching
rule for $V$. A fixed vector with all first-slot components zero
has every slot component zero by horizontal propagation. This proves
injectivity as well.
\end{proof}

For $h\in H$ write $m(h)$ for the column of its two internal color
masses and
\[
                       Z(h)=\sum_l z(l)\norm{P_lh}^2 .
\]
In particular $\on^\top m(h)=\norm h^2$ with $\on=(1,1)^\top$.
For $h\in E_s$, $g=T_s h$, and $i$ the bit of $s$,
\begin{equation}\label{evolve}
             m(h)=M_i m(g),\qquad Z(h)=D_s Z(g).
\end{equation}
To verify these identities, group first positions by full packet
data. Every serial position of a packet type has the same mass on
$h$ as its first position. Summing their contributions gives
$M_i e_c$ and $D_s z'$ times that first mass. Summing first masses
over packets with the same parent data gives the corresponding
mass of $g$ by $V$. There is no need to require that the parent
label specify how its column will be split.

For a component $h$ of one terminal class, with symbol $s$ and seed
$w$, the same horizontal argument gives
\begin{equation}\label{terminal}
                m(h)=\mu w,\qquad Z(h)=\mu D_s v ,
\end{equation}
where $\mu$ is the squared norm of its first-position component.
A class here can contain several choices of preceding symbol.
The cyclic mass equality is valid after summing over those choices.

\section{Exhaustion by finite histories}\label{exhaust}

A direct iteration of \eqref{evolve} produces a branching sum
of nonnegative terminal color vectors with a remainder. The norm
loss in going down a level is at least the factor contributed by
the shortest packet, whereas the backward transport of color counts
may involve the longest packets. A bound using just the ratio of
those two lengths need not tend to zero. We instead keep the
compressed color frequency as an operator.

\subsection{A spectral normalization}

Let $F$ be the compression of the first internal color projection to
$H$. This is a positive contraction, usually not a projection. Its
quadratic form is the first entry of $m(h)$, and $I-F$ gives the
second entry. If a class is horizontally preserved, its projection
on the active space commutes with both the first color projection
and the orthogonal projection onto $H$. Thus on $H$ its projection
commutes with $F$.

For a symbol $s$ of bit $i$, let $F_E$ and $F_J$ be the restrictions
to $E_s$ and $J_s$. Put
\[
 \begin{split}
  d_s(x)&=\on^\top M_i (x,1-x)^\top,\\
  p_s(x)&=e^\top M_i (x,1-x)^\top,\qquad
  f_s(x)=\frac{p_s(x)}{d_s(x)} .
 \end{split}
\]
The two functions $d_s,p_s$ are affine, $d_s\ge A+1$ on $[0,1]$,
and $f_s$ is injective there. Indeed two normalized nonnegative
columns with equal new first frequency have proportional images, so
are equal by invertibility of $M_i$. By summing the two entries
of the first identity in \eqref{evolve}, and then taking its first
entry alone, polarization gives
\[
          I_{E_s}=T_s^* d_s(F_J)T_s,\qquad
          F_E=T_s^* p_s(F_J)T_s .
\]
The operator $d_s(F_J)$ is positive definite. Lemma~\ref{bij}
shows that
\[
            W_s=d_s(F_J)^{1/2} T_s:E_s\longrightarrow J_s
\]
is unitary between these spaces. In particular
\begin{equation}\label{intertwine}
                    F_E=W_s^* f_s(F_J)W_s .
\end{equation}
All uses of functions of a self-adjoint operator here amount to
applying the scalar function to each eigenvalue in finite dimension.

\begin{lemma}\label{freq}
For an eigenvector of $F_E$ of eigenvalue $y$, its images under
$W_s$ and $T_s$ are eigenvectors of $F_J$ for a single eigenvalue
$x$, with $y=f_s(x)$. On this vector
\[
                   T_s=d_s(x)^{-1/2}W_s .
\]
Vectors of different eigenvalues have images of different eigenvalues.
\end{lemma}
\begin{proof}
An eigenvector of $f_s(F_J)$ has only one $F_J$ eigenvalue since
$f_s$ is injective on its spectrum. Now apply \eqref{intertwine}
and the definition of $W_s$. Different $y$ cannot correspond to
the same $x$.
\end{proof}

\subsection{Traces of surviving histories}

Extend each $W_s$ by zero off $E_s$ in $H$, and each $T_s$ likewise.
Let $I_0$ denote the initial projection in $H$. The $E_s$ are
orthogonal, with sum the continuing subspace. The $J_s$ are also
orthogonal, with sum the later subspace. Hence the positive linear
map
\[
                        \Phi(B)=\sum_s W_s B W_s^*
\]
on operators on $H$ satisfies
\begin{equation}\label{telescoping}
        \Phi(I)=I-I_0,\qquad
        \sum_{k=0}^m \Phi^k(I_0)=I-\Phi^{m+1}(I)\le I.
\end{equation}
In particular $\tr\Phi^k(I_0)\to0$. This uses only that $\dim H$
is finite and every summand in the sum of traces is nonnegative.
It does not require a contraction in operator norm.

Fix an initial vector $h\in I_0H$. For a history
$\omega=(s_0,\ldots,s_{k-1})$ of continuing symbols define
\[
 \begin{split}
  h_\omega&=T_{s_{k-1}}\cdots T_{s_0}h,\qquad
  W_\omega=W_{s_{k-1}}\cdots W_{s_0},\\
  M_\omega&=M_{i_0}\cdots M_{i_{k-1}},\qquad
  D_\omega=D_{s_0}\cdots D_{s_{k-1}},
 \end{split}
\]
where $i_l$ is the bit of $s_l$. The empty history has the original
vector and identity matrices. The zero extensions project to the
indicated continuing classes before moving. A history need not be
consistent, but an illegal transition gives a zero vector.

\begin{lemma}\label{vanish}
For every such $h$,
\[
              \sum_{|\omega|=k}\on^\top M_\omega
                                      m(h_\omega)\ \longrightarrow\ 0.
\]
In addition $\sum_{|\omega|=k}\norm{D_\omega Z(h_\omega)}_\infty
\to0$.
\end{lemma}

\begin{proof}
First let $h$ be an eigenvector of $F$. Since class projections
commute with $F$, splitting by a continuing class either kills the
vector or preserves its eigenvalue. By Lemma~\ref{freq} each
surviving path has successive frequencies $x_0,\ldots,x_k$, with
$x_l=f_{s_l}(x_{l+1})$. If $\nu(x)=(x,1-x)^\top$, then
\[
             M_{i_l}\nu(x_{l+1})
                      =d_{s_l}(x_{l+1})\nu(x_l).
\]
Multiplying these equations gives
$\on^\top M_\omega\nu(x_k)=\prod_{l<k}d_{s_l}(x_{l+1})$.
Meanwhile $h_\omega$ is $W_\omega h$ divided by the square
root of that product. Therefore
\begin{equation}\label{massnorm}
                     \on^\top M_\omega m(h_\omega)
                                    =\norm{W_\omega h}^2 .
\end{equation}
When a projection kills the vector both sides are zero.

For general $h$, decompose it into its orthogonal $F$-eigencomponents
$h_\lambda$. They are still initial since $I_0$ commutes with $F$.
Along any fixed history, surviving distinct eigenvalues stay
distinct by Lemma~\ref{freq}. The quadratic forms of $F$ and $I-F$
therefore add on the transported components. Using \eqref{massnorm}
separately and summing yields
\[
 \begin{split}
 \sum_{|\omega|=k}\on^\top M_\omega m(h_\omega)
     &=\sum_{\lambda,|\omega|=k}\norm{W_\omega h_\lambda}^2\\
     &=\tr \Phi^k\left(\sum_\lambda h_\lambda h_\lambda^*\right)\\
     &\le \norm h^2\,\tr\Phi^k(I_0).
 \end{split}
\]
The last inequality follows by the operator order and positivity.
The right side tends to zero by \eqref{telescoping}.

Do not split the column readings $Z$ by $F$-eigenvalues, since
their cross terms need not vanish. Directly,
$\norm{Z(g)}_\infty\le L_0\norm g^2$. Each $M_i$ has minimum
column sum at least $A+1$, and each $D_s$ has maximum absolute
row sum less than $A$. Thus
\[
 \norm{D_\omega Z(h_\omega)}_\infty
 \le L_0 A^k \norm{h_\omega}^2
 \le L_0\left(\frac{A}{A+1}\right)^k
                 \on^\top M_\omega m(h_\omega).
\]
This also proves the second assertion.
\end{proof}

\subsection{No cancellation of incorrect prefixes}

\begin{proof}[Proof of Theorem~\ref{thm:c}]
The ordinary realizations in Section~\ref{packets} give exactness
for every nonzero vector on the indicated side. Conversely take a
nonempty exact schedule in the two graphs formed by bundling positions.
Use a fixed vector $e_j$ of the expanded transfer and let $h$ be its
initial part. Then $h\in I_0H$, $m(h)=(a,b)^\top$ and
$uZ(h)=0$ by \eqref{zeroscore} and the hidden-count assertion.

Split $h$ into terminal classes by symbol and seed, and continuing
classes $E_s$. This splitting adds both $m$ and $Z$ because each
class is an orthogonal sum of label spaces. For each continuing
piece apply \eqref{evolve} and then split again. At depth $k$
the surviving contributions are
\[
       \sum_{|\omega|=k} M_\omega m(h_\omega),
       \qquad
       \sum_{|\omega|=k} D_\omega Z(h_\omega).
\]
By Lemma~\ref{vanish} both tend to zero. The terminal contributions
for a history $\omega$ followed by terminal symbol $s$ and seed $w$
are, by \eqref{terminal},
\[
                  \mu M_\omega w,\qquad
                  \mu D_\omega D_s v,\qquad \mu\ge0 .
\]
If $\mu>0$ the state conditions make the symbol sequence
admissible. Indeed an initial component has the required first state,
every image of $T_{s_l}$ is in the later class remembering $s_l$,
and the terminal class requires acceptance. Applying $u$ to the
column equation gives a sum of nonnegative scores with weights
$\mu$ and limit zero. Thus every positively weighted score vanishes.
Every such sequence is a true prefix of $t$, including its terminal
bit.

It follows that the corresponding transported color vector
$M_\omega w$ is a generator from Lemma~\ref{seeds}. Their
nonnegative real combinations and limits remain in the closed
sector. Thus $b\le\tau_A a$. The empty product is exact. The
bundling of the two positions squares the common base and retains
all the bounds as in Section~\ref{positions}.
\end{proof}

\begin{cor}\label{nonsemi}
The exact monoid of Theorem~\ref{thm:c} equals its saturation and
is not semilinear.
\end{cor}
\begin{proof}
The defining inequality is homogeneous. In any linear set in the
sector every nonzero period lies in the sector by taking limits
along its multiples from the base. Thus the slopes of the nonzero
base and period vectors are defined, rational and at most $\tau_A$.
Every nonzero sum has slope a weighted mean of these slopes, with
weights proportional to first coordinates. A finite union would
therefore have supremum strictly below $\tau_A$. The points
$(q,\lfloor q\tau_A\rfloor)$ approach that boundary.
\end{proof}

\subsection{A general prefix criterion}

The specific score was used only to ensure nonnegativity and to
recognize all prefixes. We give a more general version to make
explicit the range of sectors provided by the same method.

\begin{prop}\label{moresectors}
Fix a finite alphabet $\mathcal D$ and an infinite word $t'$ on
that alphabet. Suppose there is a finite alphabet of annotated
symbols projecting to $\mathcal D$, a regular language of admissible
nonempty annotated words, and integer matrices $D_s$ with a row $u$
and a column $v$ as in \eqref{scoreeq}. Suppose every admissible
word has nonnegative score and the projected words admitting a
zero-score annotation are exactly the nonempty prefixes of $t'$.
For each $i\in\mathcal D$ choose positive integers $c_i,d_i$
both greater than $\max_s\norm{D_s}_\infty+1$. Put
\[
          \gamma=[0;c_{t'_0},d_{t'_0},c_{t'_1},d_{t'_1},\ldots].
\]
Then the whole monoid $b\le\gamma a$ has a realization with every
error parameter.
\end{prop}
\begin{proof}
Take $M_i=B(c_i)B(d_i)$. These matrices are positive, unimodular
and have minimum column sum strictly larger than all score norms
and at least two. The convergents through even numbers of digits
are increasing and their column intervals shrink as in
Section~\ref{words}. The infinite simple continued fraction is
irrational. For a direct check, if a nonzero integral ray had
its slope, the inverse of each prefix product would carry a fixed
positive integral column on the ray to a nonzero nonnegative
integral column. Pushing forward again would make the original
sum of coordinates at least $2^j$ for every prefix of length $j$
in blocks, impossible. The seed argument therefore applies.
Record a finite accepting path in the automaton as the entering
and leaving states on each symbol. The packets \eqref{packet},
the adjoint proof of Lemma~\ref{bij}, and the exhaustion argument
only use the dimension of the score, the norm inequality and the
stated properties of the matrices. With the new symbols they give
the same two implications for $\gamma$.
\end{proof}

\begin{example}
Every fixed point of a substitution on a finite alphabet in which
all images have length at least two, with a specified initial
letter beginning its own image, satisfies the prefix hypothesis
of Proposition~\ref{moresectors}. Annotate by whole images, at
most one proper nonempty prefix of an image and then empty images.
Use a base exceeding the alphabet size and nonzero digits for the
letters. The same quadratic monomials in the two codes give the
score. To check the prefix assertion, at index $j>0$ the image
letter producing that index belongs to the first $j$ source letters,
since they produce at least $2j$ symbols. Induction proves that the
only possible source word with equal strings is the true prefix.
This permits unequal image lengths. No assertion that all resulting
continued fractions are transcendental is needed.
\end{example}

\section{Multiplication with one marked site}\label{grid}

We turn to recognition of semilinearity. The key observation is
that the occurrence of a visible color exactly once can control a
whole fixed space, independently of the number of hidden labels.
The construction does not require a common classical array obeying
all the word identities.

\subsection{The grid identity}

Use a visible color whose set of sites is denoted by $R$. Let $N_0$
be the total number of sites. Introduce three flags $X,Y,A$ with
\[
                     X,Y\subseteq A,\qquad X\cap Y=R.
\]
Every site chooses its flags as part of its label. The equalities
and inclusions hold pointwise. In the operator model we use the
same letters for projections, so in particular $XY=R$.

Take four permutations with forward actions $U,V,D,E$, all
preserving $A$ and its complement. On $A$ impose the word identities
\begin{equation}\label{gridrel}
             UV=VU,\qquad DUD^{-1}=U^2,\qquad EVE^{-1}=V^2 .
\end{equation}
Require $V$ to preserve $X$ and $U$ to preserve $Y$, including the
corresponding complements. On $A$ add two parity bits. The first
changes under $U$ from every source in $A\setminus X$ and the second
under $V$ from every source in $A\setminus Y$.

\begin{lemma}\label{product}
If $R$ is a single visible site, every simultaneous reading
\eqref{read} gives counts $x,y,z$ of $X,Y,A$ with
\[
                              xy=z .
\]
Conversely for positive odd $x,y$ with $xy\le N_0$, a list with one
marked site admits ordinary flags and permutations with these
counts.
\end{lemma}
\begin{proof}
Work on the subspace $A\HH$. Both $U$ and $V$ lack the eigenvalue
$-1$ there by \eqref{gridrel} and the finite spectrum argument of
Lemma~\ref{red}. Consequently a $U$-fixed vector $g$ killed by $X$
vanishes. Indeed it lies on the sources where the first parity
changes. The sign involution $J$ of that bit gives
$UJg=-JUg=-Jg$, which forces $g=0$. Likewise a $V$-fixed vector
killed by $Y$ vanishes.

Put $F=\Fix(U)\cap\Fix(V)$ on the active space. The map
$g\mapsto Rg$ is injective on $F$. For $g\in F$ with $Rg=0$,
the vector $Xg$ is $V$-fixed because $X$ commutes with $V$,
and $YXg=Rg=0$. Hence $Xg=0$, and the preceding $U$ argument
gives $g=0$.

The color $R$ occupies exactly one entire summand $H_0$ of
$\HH=H_0^{\oplus N_0}$, so $\dim F\le \dim H_0$. On the other hand
$f_j=Ae_j$ belongs to $F$ for every $j$. On the marked site its
restriction is exactly $h_j$. Thus these vectors span $F$, and
they are mutually orthogonal because $A$ is diagonal at each
site in the common basis. This dimension argument would fail with
only one known fixed vector if $\dim H_0$ were greater than one.

Let $P,Q$ be the orthogonal projections onto the fixed spaces of
$U,V$ on $A\HH$. They commute since $U,V$ are commuting unitaries,
and $QP$ projects onto $F$. Fix a basis index $j$ and write $x,y,z$
for the corresponding counts, with $z\ge1$. The vector $Xf_j$ is
$V$-fixed and $Yf_j$ is $U$-fixed. Their inner product is
$\norm{Rf_j}^2=1$. On inserting the two projections, we get
\begin{equation}\label{innerprod}
        1=\ip{Xf_j}{Yf_j}
          =\ip{Xf_j}{QP Yf_j}
          =\frac{xy}{z}.
\end{equation}
Indeed the inner products of $Xf_j,Yf_j$ with $f_i$ vanish for
$i\ne j$ by simultaneous diagonality. For $i=j$ they are $x,y$
respectively and $\norm{f_j}^2=z$. This proves the required identity.

Conversely identify $xy$ sites including the marked one with the
grid $(\Z/y\Z)\times(\Z/x\Z)$, putting the marked site at $(0,0)$.
Take $U,V$ to translate the first and second coordinates by one,
respectively, and $D,E$ to double those respective coordinates.
The side lengths being odd, doubling acts bijectively. Set $X$ to
be the first-coordinate zero set and $Y$ the second-coordinate zero
set. On each coordinate of size $m$ alternate the parity along
the list $1,2,\ldots,m-1,0$. The only exempt edge starts at zero.
When $m=1$ use the constant bit. Extend the four permutations by
identities off the grid. All the required relations hold.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[scale=.96,>=Latex]
\fill[ocean!12,rounded corners] (-.28,-.34) rectangle (.28,2.34);
\fill[rust!11,rounded corners] (-.32,-.28) rectangle (4.32,.28);
\foreach \i in {0,...,4}{
 \foreach \j in {0,...,2}{\fill[ink] (\i,\j) circle (2.15pt);}
}
\fill[rust] (0,0) circle (3.6pt);
\foreach \i in {0,...,3}{
\draw[->,ink] (\i+.11,1)--(\i+.89,1);}
\foreach \j in {0,1}{\draw[->,ink] (3,\j+.11)--(3,\j+.89);}
\node[below left,rust] at (-.2,-.1) {$R$};
\node[above,ocean] at (0,2.3) {$X$};
\node[right,rust] at (4.35,0) {$Y$};
\node[above] at (1.5,1) {$U$};
\node[right] at (3,1.55) {$V$};
\node[anchor=west,align=left] at (5.65,1.2)
 {$x=3$\\$y=5$\\$z=15$};
\end{tikzpicture}
\caption{An ordinary realization of the product law. The horizontal
and vertical translations wrap modulo 5 and 3. On the operator
side the projection to the common fixed space replaces the grid.}
\end{figure}

The proof does not give a partition of the active sites of an
arbitrary code into rows and columns. It gives the scalar equation
\eqref{innerprod} for every $j$ with the same operators. In
particular whenever the unique marked site is present and multiple
applications use independent flags, the equations hold on the same
list of numbers selected by any one $j$.

\subsection{Arithmetic with a linear bound on all counts}

Call a predicate $P(a)$ on $a\in\N^d$ \emph{bounded existential
arithmetic} here if it has the form
\begin{equation}\label{bounded}
 \exists\,0\le w_1,\ldots,w_k\le D_0(|a|+1)^{d_0}
                          \quad\varphi(a,w)
\end{equation}
where the witnesses are integers, $D_0,d_0$ are fixed positive
integers and $\varphi$ is a Boolean combination of comparisons
between integer polynomials. The numerical bound is polynomial
in the counts themselves.

\begin{lemma}\label{digits}
Predicate \eqref{bounded} can be written effectively using existential
nonnegative variables with a semilinear constraint and finitely many
equations $uv=w$, in such a way that every variable and every product
value is bounded by $L(|a|+1)$ for a fixed integer $L\ge1$. The
bounds can be included in the semilinear constraint.
\end{lemma}

\begin{proof}
Put $m=|a|+1\ge1$. Move negative terms of each comparison to the
other side, making each polynomial evaluated separately nonnegative
with nonnegative coefficients. Add the witness bounds as explicit
comparisons. Use a fixed finite list of additions and multiplications
to evaluate these polynomials. All values on witnesses in range,
including intermediate values, are bounded by $D'm^r$ for suitable
positive integers $D',r$.

Introduce a base $B$ by
\[
                  B\ge2,\qquad (B-1)^2\le m<B^2.
\]
This is $1+\lfloor\sqrt m\rfloor$. The two square gates involve
values at most $4m$ since $B\le2\sqrt m$. Express the inputs,
constants, witnesses and intermediate values by lists of $\ell$
digits from $0$ to $B-1$, with least significant digit first. Choose
$\ell$ fixed so that $B^\ell>D'm^r$ for all $m$, for instance
$2r+\lceil\log_2(D'+1)\rceil$. The existence of these expansions
is required for true instances. For the converse, values represented
by the chosen digits will satisfy the original equations exactly.

For inputs and constants, equate the digit expansion to the actual
value by Horner's rule starting from the highest digit. The prefixes
and intermediate products are at most the final value since digits
are nonnegative. No unbounded full value is stored for a witness
or for an intermediate polynomial with superlinear size. Comparisons
of digit lists are Boolean combinations of equalities and inequalities
at fixed positions, hence semilinear.

For multiplication of two lists $p,q$ giving list $s$, use the
equations, for $0\le k<2\ell$,
\begin{equation}\label{digitproduct}
     c_k+\sum_{\substack{i+j=k\\ 0\le i,j<\ell}}p_iq_j
                      =s_k+B c_{k+1},
            \qquad c_0=c_{2\ell}=0 ,
\end{equation}
where $s_k=0$ beyond the list. All carries are nonnegative. For a
true product, successive division with remainder gives the carries,
and induction gives $c_k\le\ell B$ because
\[
               \ell B+\ell(B-1)^2\le\ell B^2 .
\]
Each elementary product on either side of \eqref{digitproduct}
is at most $\ell B^2\le4\ell m$. Conversely multiply the equations
by $B^k$ and sum. The carry terms telescope to zero, giving equality
of the product and the represented integer. There is no overflow
since the final carry and upper output digits are zero.

Use the same prescription for addition with $p_k+q_k$ in place of
the convolution and carries at most one. All elementary products
may be represented by separate gate outputs. The remaining
relations, including the Boolean comparisons and the bounds on
digits, are semilinear by Section~\ref{positions}. Choose $L$
large enough for the two squares, the digit and carry products,
the Horner evaluations and every constant. All required assignments
for true instances lie within the stated linear bounds. In the
other direction the digit identities and comparisons enforce the
original predicate, including its witness bounds.
\end{proof}

\section{Exact schedules on one marked section}\label{atom}

\begin{theorem}\label{section}
For any $d\ge1$ and any bounded existential arithmetic predicate
$P(a)$ on $\N^d$, each error parameter admits a realization in
$d+1$ colors of
\begin{equation}\label{atomset}
  S_P=\{0\}\ \cup\ \{(a,1):P(a)\}\
         \cup\ \{(a,b):a\in\N^d,\ b\ge2\}.
\end{equation}
The construction is effective from the predicate and its bounds.
\end{theorem}

\begin{proof}
Use Lemma~\ref{digits} with constant $L$. Choose a common integer
$M\ge 8L+1$. Expand each of the first $d$ channel types into
$M$ sites of its own input color. Expand each use of the last
type into one site of marker color $R$ and $M-1$ sites of an
auxiliary color. This gives $d+2$ colors before bundling,
with expanded count vector
\[
                   (Ma_1,\ldots,Ma_d,b,(M-1)b).
\]
The total is $N_0=M(|a|+b)$. The visible marker count is
precisely $b$, not a multiplicity $Mb$.

Represent each auxiliary variable from Lemma~\ref{digits} by
a separate flag count among the $N_0$ sites. Different flags may
overlap without restriction. For every gate $uv=w$ introduce
independent flags and generators from Lemma~\ref{product}. Impose
its grid rules, including $X\cap Y=R$, for every schedule. In
the section $b=1$ impose also the linear equalities
\begin{equation}\label{odd}
        x=2u+1,\qquad y=2v+1,\qquad z=4w+2u+2v+1,
\end{equation}
where $x,y,z$ are the three counts for that grid. We use this
odd encoding to avoid a restriction on the parity of $u,v$ and
to permit zero.

For clarity, the global constraint on the joint histogram of refined
labels is the union of the following three sets.
\begin{enumerate}
\item The zero histogram.
\item Histograms with $b=1$, with the displayed expanded counts
for some $a\in\N^d$, satisfying the semilinear part of
Lemma~\ref{digits} and all the equalities \eqref{odd}.
\item All histograms with $b\ge2$.
\end{enumerate}
In this description every flag count and color count is a linear
sum of the label multiplicities. Each condition is semilinear,
including the existential linear recovery of $a$ from $Ma_i$.
The union is an additive monoid. Any sum of two nonzero admitted
histograms has at least two markers, so no linear test in the
middle case is needed for their sum. Proposition~\ref{hidden}
applies.

If $b=1$ and a schedule is exact, take its operator realization
including the extra count flags. For any reading the middle
condition holds. In each grid the unique marker is a whole
summand of rank $\dim H_0$ even after the label refinements.
Equation \eqref{innerprod} forces $xy=z$ throughout that reading.
Substituting \eqref{odd} and canceling gives $uv=w$ for every
gate. The semilinear conditions therefore give $P(a)$ by
Lemma~\ref{digits}.

Conversely take $b=1$ and a true assignment to the bounded variables.
There are enough sites to mark each variable independently.
For every gate the proposed side lengths are positive odd and
the area is
\[
       (2u+1)(2v+1)=4w+2u+2v+1
           \le 8L(|a|+1)+1\le M(|a|+1).
\]
Choose a grid of that size containing the single marker, with
that marker as its origin. All grids can use the same physical
sites because they have separate permutations and flags. The
refined histogram satisfies the middle condition and has an
ordinary realization by Proposition~\ref{hidden}.

With $b\ge2$ set every $X=Y=A=R$ and take the four actions of
each grid to be identities, so no parity constraint applies. Use
arbitrary variable flags. The last histogram condition suffices.
If $b=0$ and the input is nonempty the count condition fails
for every reading. The empty schedule is admitted as usual.

Finally take the indicated products of $M$ position graphs,
reusing an input color $M$ times for each of the first $d$
types and using the marker graph once and the auxiliary graph $M-1$ times
in the last type.
Section~\ref{positions} gives the common base $K_0^M$ and all
promised bounds. The construction is effective.
\end{proof}

\subsection{Examples and consequences}

For $d=1$, the section $b=1$ can be the squares, the composites
or the sums of two squares. In these examples the witnesses can
be bounded by $a+1$. For the squares, an explicit description of
all attaining schedules is
\[
    (0,0),\qquad (k^2,1)\ (k\in\N),\qquad (a,b)\ (b\ge2).
\]
The section is infinite with unbounded gaps, so is not ultimately
periodic. In contrast, after multiplying schedules by two, the
answer at a nonzero schedule depends only on the presence of
the marker color. Examples in which the section is finite have
the very same saturation.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.62cm,y=.78cm]
\foreach \i in {0,...,16}
 {\foreach \j in {0,...,3}
   {\fill[black!20] (\i,\j) circle (1.7pt);}
  \foreach \j in {2,3}{\fill[ocean] (\i,\j) circle (2.2pt);}}
\foreach \k in {0,1,4,9,16}
 {\fill[rust] (\k,1) circle (2.65pt);
  \node[below,font=\small] at (\k,-.15) {$\k$};}
\fill[ocean] (0,0) circle (2.2pt);
\foreach \j in {0,...,3}{\node[left] at (-.32,\j) {$\j$};}
\draw[->] (-.28,-.19)--(16.8,-.19) node[right] {$a$};
\draw[->] (-.28,-.19)--(-.28,3.65) node[above] {$b$};
\end{tikzpicture}
\caption{The single-use section can be the squares while every
higher section is full. The missing points of the section all
become exact after doubling.}
\end{figure}

For $d=2$ the predicate $P(a_1,a_2)$ may be $a_2=a_1^2$.
Each point $(a_1,a_1^2,1)$ is then indecomposable in the
nonzero part of the schedule monoid. More generally every point
of marker count one in \eqref{atomset} is indecomposable, since
each nonzero summand would need a marker. This is why choices
among nonlinear tests can be accommodated on that section without
forcing incompatible choices on sums.

\section{Recognizing semilinearity}\label{recognize}

A direct appeal to undecidability of the existence of an exact power
would not suffice here. Our reduction fixes the answer to every
question about existence after repetition. It uses instead the
behavior along an affine line of schedules.

\subsection{Two elementary tests}

A unary set $L\subseteq\N$ is \emph{ultimately periodic} when there
are integers $m>0,N\ge0$ such that $a\in L$ if and only if
$a+m\in L$ for all $a\ge N$.

\begin{lemma}\label{unary}
For $P$ a unary predicate, the set $S_P$ in \eqref{atomset} is
semilinear if and only if $\{a:P(a)\}$ is ultimately periodic.
\end{lemma}
\begin{proof}
A semilinear set remains semilinear after taking the section at $b=1$
and projecting to the first coordinate. A unary linear set with a
positive period generator $m$ contains all sufficiently large members
of each residue class modulo $m$ which it meets. Indeed one can add
$m$ to the least member of that class any number of times. A unary
linear set with no positive generator is a singleton. Finite unions
are ultimately periodic by taking a common multiple of the periods
and increasing the threshold.

Conversely an ultimately periodic set is a finite union of points
and arithmetic progressions. Embed it at $b=1$, and adjoin the
origin and the linear set $(0,2)+\N^2$.
\end{proof}

We use the Davis--Putnam--Robinson--Matiyasevich theorem
\cite{DPR,Mat,MatBook} in the following form. For a fixed computably
enumerable relation $E$ on tuples of natural numbers there is an
integer polynomial $F$ such that
\[
             x\in E\quad\Longleftrightarrow\quad
             (\exists u\in\N^k)\ F(x,u)=0.
\]
The theorem has no bound on the witnesses. We will require only a
single witness for each fixed true input to fit under a growing
bound at all sufficiently large members of a progression.

\subsection{The completeness proof}

\begin{proof}[Proof of Theorem~\ref{thm:d}]
For membership in $\Sigma^0_2$, guess a finite list of bases and
period lists in $\N^2$. For every $(a,b)$ test that membership in the
corresponding union agrees with the independence number equality for
that pair. The equality is decidable by exhaustive search on a finite
graph. Membership in a given linear set is also decidable directly,
since zero periods can be removed and the sum of the remaining
multiplicities cannot exceed $a+b$. These number quantifiers give
the claimed upper bound with no assumptions on the two graphs.

For hardness start from an arbitrary predicate
\[
                         \exists j\ \forall t\ R(e,j,t)
\]
with $R$ decidable. Number the primes in increasing order starting
at index zero. At stage $s$ choose the least $j\le s$ such that
$R(e,j,t)$ holds for all $t\le s$. If there is none choose
$s+1$. Enumerate the prime of the chosen index into $E_e$.
The relation $p\in E_e$ is uniformly computably enumerable.
If a true witness $j_*$ exists, the chosen indices are bounded by
$j_*$ once $s\ge j_*$. If there is no such witness, every initial
finite list of candidates is eventually excluded by their finitely
many counterexamples. Hence
\begin{equation}\label{finiteprimes}
                         E_e\text{ is finite}
                   \quad\Longleftrightarrow\quad
                         \exists j\ \forall t\ R(e,j,t).
\end{equation}

Apply the Diophantine theorem to the one relation on $(e,p)$,
obtaining a fixed polynomial $F(e,p,u)$ with nonnegative existential
witnesses $u$. With $e$ now a parameter, define
\begin{equation}\label{primecond}
 P_e(a)\ \Longleftrightarrow\
 \begin{cases}
 \text{there are }p,q,u_1,\ldots,u_k\in\{0,\ldots,a+1\}\\
 \text{such that }a=pq,\quad q\ge2,\quad F(e,p,u)=0 .
 \end{cases}
\end{equation}
Every accepted number is composite, since $p$ must be a prime of
$E_e$. For each $p\in E_e$ choose one witness $u$ for membership.
All sufficiently large multiples $a$ of $p$ allow that same witness,
as well as $q=a/p\ge2$, under the bound $a+1$. Thus the accepted set
contains a full tail of the multiples of each of these primes.

If $E_e$ is finite, the accepted set differs in only finitely many
places from the union of the corresponding progressions of multiples,
so is ultimately periodic. This includes the empty case. If $E_e$
is infinite and there were an ultimate period $m>0$, choose
$p\in E_e$ not dividing $m$. The large multiples of $p$ meet
every residue class modulo $m$, and hence every class would be
eventually accepted. This contradicts omission of every prime.
The accepted set is therefore ultimately periodic exactly when
$E_e$ is finite.

Apply Theorem~\ref{section} to \eqref{primecond} with $d=1$.
Substitution of $e$ in a fixed polynomial and the construction of
the graphs from that bounded predicate are effective. In particular
the construction never tests finiteness of $E_e$, nor does it use
the unbounded witnesses for membership of any specific prime.
Lemma~\ref{unary} and \eqref{finiteprimes} give a computable many-one
reduction with the required promises.
\end{proof}

\begin{cor}\label{sat}
The hardness in Theorem~\ref{thm:d} persists with the additional
promises
\[
 \sat(S)=\{0\}\cup\{(a,b):b\ge1\},\qquad
                 S-S=\Z^2,\qquad 2\sat(S)\subseteq S ,
\]
where $2\sat(S)$ denotes the dilation by two.
\end{cor}
\begin{proof}
No multiple of a positive horizontal vector is exact, and the
double of every schedule with positive second coordinate is exact.
Also, $P_e(0)$ is false because zero is not composite.
The exact points $(0,2),(0,3),(1,2)$ generate $\Z^2$ as a group.
Differences of elements of a monoid form its generated group.
\end{proof}

\subsection{A single fixed pair}

\begin{theorem}\label{fixedpair}
For any computably enumerable set $W\subseteq\N$ there are two
fixed connected graphs satisfying \eqref{common}, \eqref{error}
for a prescribed $C$, and the promises of Corollary~\ref{sat}, with
the following property. For every $k\in\N$ the progression of schedules
\begin{equation}\label{progress}
                  (2^{k+1}t+2^k-1,1),\qquad t\in\N,
\end{equation}
is either entirely missed, for $k\notin W$, or entirely exact from
some term on, for $k\in W$.
\end{theorem}
\begin{proof}
The set $\{2^k:k\in W\}$ is computably enumerable. Choose a polynomial
$F(m,u)$ whose nonnegative existential projection is this set.
Use Theorem~\ref{section} for the predicate
\[
 \exists\,m,t,u_1,\ldots,u_r\in\{0,\ldots,a+1\}
                \quad a+1=m(2t+1),\qquad F(m,u)=0 .
\]
Along \eqref{progress}, the largest power of two dividing $a+1$ is
$2^k$. Since $m$ is a power of two and its cofactor is odd, it must
be this power. Thus a hit requires $k\in W$. If $k\in W$, choose
one witness $u$. The witness and the required $m,t$ fit in the
displayed bound on a tail of the progression.
\end{proof}

Choosing $W$ computably enumerable complete gives completeness of
the hit problem on this family of progressions. Indeed each
individual equality is decidable so one can enumerate hits. In
Shah's construction \cite{Shah} the queried sets are rays through
the origin. Here the saturation on every ray is fixed by the
promises, and the additional information is carried by a single
parallel section.

\begin{cor}
There is a fixed pair as in Theorem~\ref{fixedpair} for which no
computable function of $k$ bounds the first hitting index on all
progressions \eqref{progress} that are hit.
\end{cor}
\begin{proof}
With $W$ undecidable, a computable bound would let one check just
the finitely many terms up to that bound and decide $W$.
\end{proof}

\section{Scope of the constructions}\label{scope}

We end by separating three effects of existential choices on the
resulting graphs.

First, hidden types in Theorem~\ref{thm:b} may be assigned differently
for different visible schedules. The construction still uses one list
of graphs. For any visible schedule, the proof of necessity gives a
single integer witness for all tests on the hidden counts. If one
were instead to merge colors after independently constructing the
two tests of Example~\ref{hidex}, each could choose its own split of
$b$. The result could admit infeasible schedules. For example at
$(a,b)=(1,1)$, the first test alone accepts $v=1,w=0$ and the second
alone accepts $v=0,w=1$. No common split exists. The common-basis
argument is what excludes this ambiguity.

Second, a fixed operator realization need not specify a finite
substitution history. In Theorem~\ref{thm:c} the history calculation
gives a convergent sum of color vectors weighted by nonnegative reals.
For the converse this suffices because the desired cone is closed
and convex. It would not prove the converse for an arbitrary nonconvex
union of sectors or a condition on the denominators of the terminal
weights. The passage back to individual lattice points uses
unimodularity in the ordinary construction, separately from the
operator proof.

Third, the arithmetic freedom in Theorem~\ref{section} comes from
a visible section that sums into a region of automatic attainment.
For a general proposed monoid it is necessary to control what happens
to all pairwise sums. The fixed-space argument for multiplication
also depends on having one marked summand. With several marked
summands, injectivity of restriction to their sum would no longer
bound the common fixed space by $\dim H_0$, and the equality
\eqref{innerprod} would require additional information.

Thus Theorem~\ref{thm:a} gives all semilinear laws, the sector
constructions impose exact homogeneous boundaries, and the arithmetic
construction permits very irregular behavior on a first section.
A characterization for arbitrary additive monoids even in two
coordinates, in the sense of \cite[Open Question 1]{Shah}, is left
open by these proofs. The sizes of the alphabets have also been
allowed to grow freely. Finding economical graphs for specific
laws such as \eqref{three} is a separate question.

\section*{Disclosure}
The mathematical development, drafting and informal checking of this
manuscript were predominantly AI-generated under the direction of
David Ganz. No formal verification or independent human review is
claimed.

\end{document}